\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}

\newcommand{\Ql}{\QQ_\ell}

\newcommand{\tr}{\mathrm{tr}}

\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\cD}{\mathcal{D}}

\newcommand{\vp}{v_p}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}

\title[Averaged Hodge bounds]{Averaged Hodge bounds and Cartier tests for projective character sums}

\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Averaged Hodge bounds and Cartier tests for projective character sums}}
\dedicatory{Research manuscript}
\date{1 January 2027}
\begin{abstract}
For multiplicative character sums on a smooth projective variety with
transverse divisors, we compare the Newton polygon with the pointwise
average of logarithmic Hodge polygons along a character orbit. The
comparison holds for a smooth lift of the pair with its sections, in
particular for smooth complete intersections. A three-point example
fixes the sign in the character convention. We give coefficient tests
for contact at specified vertices. In dimensions at most two the
higher Hasse--Witt series of a character and its inverse determine the
whole polygon. In arbitrary dimension we give finite precision bounds
for filtered Cartier operators. For evaluation hyperplanes we determine
exactly when averaging introduces a strict gap in the exterior-power
bound. For six lines in the plane we obtain a digit criterion for
generic equality in the alternating-weight case.
\end{abstract}

\maketitle
\enlargethispage{4pt}
\tableofcontents

\section{Main results}\label{sec:main}

Adolphson and Sperber \cite{ASprojective} proposed an averaged
Hodge bound for sums on a smooth complete intersection, building
on Dollarhide's calculations for projective space. The relevant
Hodge filtration arises from a logarithmic complex, and Frobenius
permutes its character indices. We construct a smooth proper cover
that realises the whole orbit simultaneously. This gives the
pointwise bound and clarifies how the sign of a Teichm\"uller
exponent affects the result. Our second question is how to decide
contact with this bound from finite data. The treatment of the
first strip of slopes uses a circular expansion, whereas higher
strips require explicit control of the pole orders. We give the
two calculations here, including the inversions that remove
unwanted projective factors.

Fix a prime $p$, $a\ge1$ and $Q=p^a$. Use $\vp(p)=1$ and slope
$\vp(\alpha)/a$ for a reciprocal root $\alpha$. For finite-field
elements use Teichm\"uller representatives $[x]$, including $[0]=0$.
Set $\kappa_p(l)=l-\lfloor l/p\rfloor$ for $l\ge0$. For a character
$\chi_i=[\,\cdot\,]^{(Q-1)\theta_i}$ use $0<\theta_i\le1$ and let
$\theta_{i,c}$ be the representative of $p^{-c}\theta_i$ modulo one
in this interval. Inverse powers are taken on the cyclic group of
denominators dividing $Q-1$.
\subsection{Projective sums and the role of the faces}
Let $N\ge0$ and let $X\subset\PP^N$ be smooth projective of pure dimension $d$
over $\FF_Q$. Take homogeneous forms $f_i$ of degrees $d_i>0$
and multiplicative characters $\chi_i$ with
$\prod_i\chi_i^{d_i}=1$, at least one nontrivial. All characters
are extended by zero. Write $D_i=X\cap\{f_i=0\}$, $D=\bigcup_i D_i$.
Assume all scheme-theoretic intersections of these divisors are
smooth of the expected codimension or empty. Put
\[
 S_r(X)=\sum_{x\in X(\FF_{Q^r})}\prod_i
 \chi_i\bigl(\mathrm{N}_{\FF_{Q^r}/\FF_Q} f_i(x)\bigr),\qquad
 L_X(T)=\exp\left(\sum_{r\ge1} S_r(X)T^r/r\right).
\]
The character relation makes the summand independent of the
homogeneous coordinates. Write $\chi_{\mathrm{cpt}}$ for the compactly supported geometric Euler characteristic.

\begin{maintheorem}[The projective character factors]\label{thm:projective}
The series $P_X=L_X^{(-1)^{d+1}}$ is a polynomial of degree
$|\chi_{\mathrm{cpt}}(X\setminus D)|$. If all characters are nontrivial, its
reciprocal roots have complex absolute value $Q^{d/2}$. In general
there is a product decomposition indexed by subsets $I$ of the
trivial-character indices. The factor for $I$ has weight $d-|I|$
and degree given in \eqref{eq:trivialstrata}, with empty strata
omitted.

Suppose further that $X$ is cut out in $\PP^N$ by forms $G_j$
and that the combined list of $f_i,G_j$ has the same intersection
property in $\PP^N$. Give the $G_j$ trivial characters. For this
enlarged list write $d_i$ for the degrees,
$\chi_i(u)=[u]^{(Q-1)\theta_i}$ and
$D_c'=\sum_i d_i\theta_{i,c}$, using $\theta_i=1$ for a trivial
character. Each reciprocal root of $P_X$ has normalised slope at
least
\begin{equation}\label{eq:projectivebound}
 \frac1a\sum_{c=0}^{a-1}
 \kappa_p\left(\left\lceil
 \frac{\max(0,N+1-D_c')}{\max_i d_i}\right\rceil\right).
\end{equation}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:projective}.\par

The first assertion gives the statement of Adolphson and Sperber
\cite[Conjecture~2.6]{ASprojective} under the indicated smooth
intersection hypothesis. We give the short cohomological deduction
and use it to isolate factors of the face product in
\cref{sec:projective}. We make no priority claim for that deduction.
The elementary estimate \eqref{eq:projectivebound} concerns the
first slope. A different argument below compares entire polygons.

\subsection{The logarithmic Hodge polygon with a fixed character convention}
For the geometric comparison we no longer require transverse
ambient defining equations for $X$. Keep the smooth intersection
conditions on $X$ in \cref{thm:projective}, first with all
characters nontrivial. Write $\chi_i(x)=[x]^{(Q-1)\theta_i}$
with $0<\theta_i<1$. For any vector $\rho$ in the orbit under
$\theta_i\mapsto\{p\theta_i\}$ put $w_\rho=\sum d_i\rho_i$. This is integral since $\prod_i\chi_i^{d_i}=1$ and the same relation holds after raising all characters to a common power of $p$.
Use a smooth projective lift of the embedded pair and the given
sections over an unramified extension of the Witt ring of $\FF_Q$,
with relative simple normal crossings. On its characteristic-zero
fibre put
\[
 h^j(\rho)=\dim H^{d-j}\big(X_0,\Omega^j_{X_0}(\log D_0)
                   \otimes\mathcal O_{X_0}(-w_\rho)\big).
\]
Here $X_0,D_0$ denote the lifted generic fibre and its boundary.
Let $g_\rho$ start at zero with slope $j$ repeated $h^j(\rho)$
times in increasing order.

\begin{maintheorem}[Averaged Hodge polygon]\label{thm:R7hodge}
Whenever this lift exists, the Newton polygon of $P_X$ for the
valuation $v_Q(Q)=1$ lies on or above
\[
            \frac{1}{a}\sum_{c=0}^{a-1}g_{\{p^c\theta\}} .
\]
The initial and terminal points agree. In particular this holds
for every smooth complete intersection with the stated transverse
divisors. In that case the Hodge numbers depend only on the
multidegrees, the dimension and $\rho$.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:R7hodge}.\par
Character conventions matter here. For the negative exponent
$\chi_i=[\,\cdot\,]^{-(Q-1)e_i}$ the input is $\theta_i=1-e_i$.
In \cref{sec:R7hodge} we show why the literal choice $e_i$ in
\cite[Conjecture~3.1]{ASprojective}, in the arXiv version specified
there, fails already on a projective line. The proof of
\cref{thm:R7hodge} uses a smooth proper cover and is independent
of the pole cost. For trivial characters the factors can instead
be treated separately on the smooth strata of
\eqref{eq:trivialstrata}.

\subsection{Cartier tests for contact with the Hodge polygon}
Keep the hypotheses of \cref{thm:R7hodge}, with nontrivial characters.
Write $H$ for its averaged polygon and $m$ for its horizontal length.
Let $G_1,\ldots,G_t$ be any positive-degree homogeneous equations
cutting out $X$ set-theoretically in $\PP^N$. No smoothness assumption
is made on the individual equations. For $B\subseteq\{1,\ldots,t\}$
use the list of all $f_i$ and the $G_j$ for $j\in B$, the latter
with trivial characters. For $N>0$ dehomogenise this list on $x_0=1$
and take coefficientwise lifts $F_i$ to the Witt ring
$\mathcal O=\mathbf W(\FF_Q)$ of total degree at most $d_i$. Here $d_i$
refers to the corresponding form in the enlarged list, and
$\theta_{i,c}=1$ at every added equation. These degree bounds
ensure that each support lies in the prescribed simplex.
For $c\in\ZZ/a$ set $J_c=\{u\in\ZZ_{>0}^N:\sum_h u_h<\sum_i d_i\theta_{i,c}\}$.
With $\sigma$ the Witt Frobenius, let $\boldsymbol\Gamma_B(z)$
act on the sum of the free modules indexed by $J_c$.
The coefficient of $z^s$ has only the following blocks:
\[
 (c+s,c)\colon\quad
 \left(\sigma^c\left([x^{p^s u-v}]
 \prod_i F_i^{\,p^s\theta_{i,c+s}-\theta_{i,c}}\right)\right)_{u\in J_{c+s},\,v\in J_c}.
\]
This is the full degree simplex case of \cref{ss:kummersetup} with zero shift.
When $N=0$ set $\det\boldsymbol\Gamma_B(z)=(1-wz^a)^{-1}$, where $w$ is the
weight of the unique point for this list. Define $A_X$ by
\begin{equation}\label{eq:A8}
 A_X(z^a)=\prod_{B\subseteq\{1,\ldots,t\}}
    \det(\boldsymbol\Gamma_B(z))^{(-1)^{N-d+|B|+1}} .
\end{equation}
The right side contains only powers of $z^a$: in each permutation
term of a determinant, the sum of the copy displacements is zero
modulo $a$, and taking a unit inverse preserves this support.
The test uses successive higher Hasse--Witt matrices when the
ordinary Hasse--Witt matrix alone gives insufficient information.

\begin{maintheorem}[Contact at a prescribed vertex]\label{thm:R8vertex}
For $1\le k\le m$ with $H(k)-H(k-1)<1$ we have
\[
 p^{-aH(k)}[T^k]A_X\ \equiv\ p^{-aH(k)}[T^k]P_X\pmod p
\]
with both sides integral. At an interior vertex this residue is
nonzero exactly when the Newton polygon meets $H$ there. For
$d\le2$, these tests for the characters and their inverses decide
equality at every vertex. The two series through degree $m$ also
determine the entire Newton polygon in these dimensions.

In every dimension a finite collection of the pole matrices of
\cref{thm:allcost} determines the Newton polygon and the initial
polynomial at each slope. Only normalised slopes through $d/2$ are
needed for each of the two character lists. Equations
\eqref{eq:R8cuts} and~\eqref{eq:R8support} give explicit precision
and contact tests. The construction extends to mixed characters
stratum by stratum.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:R8vertex}.\par

The passage from curves to higher dimension can force strict
inequality. Take $r$ distinct marked points on $\PP^1$ over
$\FF_Q$ and nontrivial characters with product one. On
$\operatorname{Sym}^n\PP^1=\PP^n$ use the $r$ hyperplanes of divisors
containing each marked point, with the corresponding characters.
Let $\mathcal N_n,H_n$ denote the Newton and averaged Hodge polygons.
Put $M=r-2$. For a polygon $F$ of length $M$, let $F^{[n]}$ have
the sorted sums of $n$ distinct indexed slopes of $F$, including
multiplicities. All polygons start at zero.

\begin{maintheorem}[Exterior powers and averaging]\label{thm:R8ext}
For $1\le n\le M$,
\[
 \mathcal N_n=\mathcal N_1^{[n]}\ \ge\ H_1^{[n]}\ \ge\ H_n.
\]
The second inequality is strict somewhere precisely when
$2\le n\le M-2$ and the values
$w_\rho-1$ strictly between $0$ and $M$ include two differing by
at least two. For $1\le n<M$ the first inequality is an equality
of polygons precisely when $\mathcal N_1=H_1$.
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:R8ext}.\par

The middle polygon gives a sharper bound on this locus. For six
points with the same cubic character at $p\equiv2\bmod 3$, the
surface misses the middle vertex for every configuration on the
locus. We exhibit configurations attaining the sharper bound for
each such prime in \cref{sec:R8ext}.

For the full parameter space, \cref{thm:R8six} below gives a
three-by-three determinant for plane divisors of total degree six
with paired characters. In the cubic example its vanishing locus
among arrangements in general position is exactly the locus of
six dual points on a conic in characteristic two and is strictly
larger at every other prime congruent to two modulo three.

For arbitrary six-line characters with alternating weights $4,2$,
\cref{thm:R8digits} classifies generic equality by the individual
digits. It also exhibits families for each odd prime in which the
middle vertex is unattainable at every point of the parameter space.

\section{Proof strategy and dependencies}\label{sec:method}

The geometric comparison uses only the character sheaves and the lift.
The matrix calculation is independent of the lift until we compare
its result with a Hodge ordinate. We give the affine calculations in
\cref{sec:circle,sec:higher,sec:poles} so that the estimates also apply to the
coordinate sections where individual defining polynomials can vanish.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.95cm,y=-1.75cm,>={Stealth[length=1.9mm]},
 cell/.style={draw,rounded corners=2pt,align=center,text width=40mm,
 minimum height=11mm,inner sep=3pt,font=\scriptsize},
 ext/.style={cell,draw=citeblue,dashed},major/.style={cell,very thick,fill=black!5}]
\node[ext] (n0) at (0,0) {Affine vanishing and weights\\\cite{ArtinAffine,WeilIIPoles}};
\node[ext] (n1) at (1,0) {Crystalline comparison\\\cite{KatzMessing,Tsuji}};
\node[cell] (n2) at (2,0) {Circular blocks\\\cref{thm:kummer}};
\node[major] (n3) at (0,1) {Projective factors\\\cref{thm:projective}};
\node[major] (n4) at (1,1) {Averaged bound\\\cref{thm:R7hodge}};
\node[cell] (n5) at (2,1) {Signed inversions\\\cref{lem:R8double}, \eqref{eq:R8strip}};
\node[major] (n6) at (0,2) {Exterior powers\\\cref{thm:R8ext}};
\node[major] (n7) at (1,2) {Vertex tests\\\cref{thm:R8vertex}};
\node[cell] (n8) at (2,2) {Pole estimates\\\cref{thm:allcost}};
\node[cell] (n9) at (0,3) {Conic obstruction\\\cref{thm:R8six}};
\node[cell] (n10) at (1,3) {Six-line digit criterion\\\cref{thm:R8digits}};
\node[cell] (n11) at (2,3) {Exact initial polynomials\\\eqref{eq:R8gauss}};
\draw[->] (n0) -- (n3);
\draw[->] (n1) -- (n4);
\draw[->] (n2) -- (n5);
\draw[->] (n3) -- (n4);
\draw[->] (n4) -- (n6);
\draw[->] (n4) -- (n7);
\draw[->] (n5) -- (n7);
\draw[->] (n8) -- (n7);
\draw[->] (n6) -- (n9);
\draw[->] (n7) -- (n9);
\draw[->] (n7) -- (n10);
\draw[->] (n8) -- (n11);
\end{tikzpicture}
\caption{Dashed boxes give external inputs and heavy boxes the main results. The slope estimate in \cref{thm:projective} also uses \cref{thm:commonminor}; the polynomiality and weight assertions alone enter \cref{thm:R7hodge}.}
\end{figure}

\section{A circular expansion on an affine chart}\label{sec:circle}
We prove the first-strip congruence used for the projective contact test.
It works on arbitrary full-dimensional Minkowski sums. On the charts
in this paper all factors use the power rule in the notation below.

\subsection{Kummer characters and moving interior points}\label{ss:kummersetup}
Let $n\ge1$ and normalise $\vp(p)=1$.
Write $[x^v]f$ for coefficient extraction, $\operatorname{int}$ for ordinary interior and $\supp$ for the exponent support.
Fix any prime $p$, $a\ge1$, $Q=p^a$, $\mathcal O=\mathbf W(\FF_Q)$, the unramified ring of Witt vectors, and write
$\sigma$ for its automorphism lifting $x\mapsto x^p$. For each of finitely many factors choose a lattice
polytope $\Delta_j$ in $\RR^n$ and one of the following rules over $\mathcal O$:
\[
\begin{array}{c|l|l}
 &\text{support condition}&G_{j,s}\\ \hline
 \text{power}&\supp f_j\subseteq\Delta_j& f_j^{p^s-1}\\
 \text{sum}& f_j=1-\Lambda_j,\quad\{0\}\cup\supp\Lambda_j\subseteq\Delta_j
    &\displaystyle\sum_{b=0}^{p^s-1}\Lambda_j^b .
\end{array}
\]

Require $\sum_j\Delta_j$ to have dimension $n$. Use all faces of the chosen polytopes, including a full polytope even when the actual support is smaller. For a face $\tau_j$ write $(\bar f_j)_{\tau_j}$ for the sum of terms of the reduction with exponents on that face.
For each power factor choose $\theta_j\in(0,1]\cap\QQ$, and set $\theta_j=1$ for
each sum factor. Choose $\beta\in[0,1)^n\cap\QQ^n$. All denominators must divide $Q-1$.
Let $b$ be the orbit length of $(\theta,\beta)$ modulo one under multiplication by $p$.
Thus $b\mid a$. Write $\theta_{j,c}$ and $\beta_c$ for the representatives in the same
intervals of $p^{-c}\theta_j$ and $p^{-c}\beta$ modulo one, with inverse powers taken on
the subgroup of denominator dividing $Q-1$. Put
\[
 \mathcal P_c=\sum_j\theta_{j,c}\Delta_j,\qquad
 J_c=\inter(\mathcal P_c)\cap(\beta_c+\ZZ^n),\quad
 g_c=\#J_c,\quad D=\sum_{c=0}^{b-1}g_c,\quad B=(a/b)D.
\]
The weighted polytope $\mathcal P_c$ belongs to copy $c$, whereas $\Delta_j$ belongs to factor $j$. The $J_c$ need not have the same size. Define
\[
 \begin{aligned}
 G_{c,s}&=\prod_{j\ {\rm power}} f_j^{\,p^s\theta_{j,c+s}-\theta_{j,c}}
           \prod_{j\ {\rm sum}}\bigg(\sum_{i=0}^{p^s-1}\Lambda_j^i\bigg),\\
 \gamma_{c,s}&=\big([x^{p^s u-v}]G_{c,s}\big)_{u\in J_{c+s},\,v\in J_c},\\
 \boldsymbol\Gamma(z)&=\sum_{s\ge0}\boldsymbol\gamma_s z^s,\qquad
 (\boldsymbol\gamma_s)_{c+s,c}=\sigma^c\gamma_{c,s}
             \qquad (c\in\ZZ/a).
 \end{aligned}
\]
All other blocks vanish. The exponents of the $f_j$ are nonnegative integers, and
$p^su-v$ is integral. A common exposing form for a nonempty face $\tau$ of
$\mathcal P_0$ gives faces $\tau_j$ of the $\Delta_j$. Since every weight is positive,
these faces depend only on $\tau$. For $q=Q^r$ write $[y]$ for the Teichm\"uller lift
of $y\in\FF_q$, with $[0]=0$, and define
\begin{equation}\label{eq:kummer-count}
 C_r=\sum_{\varnothing\ne\tau\le\mathcal P_0}(-1)^{\dim\tau}
 \sum_{x\in(\FF_q^\times)^n}
 [x]^{-(q-1)\beta}\prod_j
 [(\bar f_j)_{\tau_j}(x)]^{(q-1)\theta_j}.
\end{equation}

Here $c$ is an index modulo $a$. All slopes of reciprocal factors $1-\alpha T$
are normalised as $\vp(\alpha)/a$. We use the determinant one on zero-dimensional spaces.
\subsection{Exterior coefficients in all degrees}\label{ss:alllevels}
For the Kummer data of \cref{ss:kummersetup} put
\[
 R(T)=\exp\left(-\sum_{r\ge1}C_r T^r/r\right),\qquad
 \mathcal E_Q(T)=\exp\left(-\sum_{r\ge1}\frac{C_r}{(1-Q^r)^n}\frac{T^r}r\right).
\]
Use $f_i=1-\Lambda_i$ for sum factors. Write
\[
 g_{c,l}=\#\left(\inter\left(\sum_i (\theta_{i,c}+l)\Delta_i\right)
                   \cap(\beta_c+\ZZ^n)\right),\qquad l\ge0.
\]
In particular $g_{c,0}=g_c$. Here $c$ runs over $\ZZ/a$.

\begin{proposition}\label{thm:kummer}
The determinant $\det(\boldsymbol\Gamma(z)^{-1})$ is $S(z^a)$ for a
unique $S\in1+T\mathcal O[[T]]$. Moreover
\[
 -[T^r]\,T S'(T)/S(T)\equiv C_r\bmod p^{ar},\qquad
 S/R\in 1+QT\mathcal O[[QT]].
\]
\end{proposition}

When an exponent vanishes, use the zeroth power one, even for
a zero polynomial. A factor identically zero after reduction
makes every face count vanish, so $R=1$ in that case.

We first expand the coefficient matrices, then close the products
around a circle. The final step compares orders of zeros on an open disc.
\subsection{Support during one turn}
For the factor with index $j$ at position $c$ put
\[
 d_{j,c}=p\theta_{j,c+1}-\theta_{j,c},\qquad
 E_c=\sum_j d_{j,c}\Delta_j.
\]
Every $d_{j,c}$ lies in $\{0,\ldots,p-1\}$, with $p-1$ for a sum factor.
We interpret $0\Delta_j$ as $\{0\}$. Telescoping the coefficients of each polytope gives
the Minkowski identities
\begin{equation}\label{eq:kummer-support}
 E_c+\mathcal P_c=p\mathcal P_{c+1},\qquad
 \mathcal P_c+\sum_{i=0}^{s-1}p^i E_{c+i}=p^s\mathcal P_{c+s}.
\end{equation}
When $b\mid s$, the sum on the left after removing $\mathcal P_c$ equals
$(p^s-1)\mathcal P_c$ by the same computation.

For each $c$ take a list $\cD_c$ of products with one choice from every factor.
The power factor contributes $f_j^{d_{j,c}}$, and the sum factor contributes
$\Lambda_j^u$ for $0\le u<p$. The lists are indexed, retaining repetitions.
Every digit in $\cD_c$ has support in $E_c$. Expanding the digits gives
\[
 G_{c,s}=\prod_{i=0}^{s-1}\sum_{A\in\cD_{c+i}}A(x)^{p^i}.
\]
For a digit $D$ define $R_0(D)=D$ and
\[
 R_h(D)=D(x)^{p^h}-(\sigma D)(x^p)^{p^{h-1}}\quad(h>0),\qquad
 D(x)^{p^i}=\sum_{h=0}^i(\sigma^{i-h}R_h(D))(x^{p^{i-h}}).
\]

The sum telescopes. The elementary implication
$U\equiv V\bmod p^s\Rightarrow U^p\equiv V^p\bmod p^{s+1}$ for
$s\ge1$ follows by the binomial theorem. Since
$D(x)^p\equiv(\sigma D)(x^p)\bmod p$, it gives the required valuation
bound. For each position $i$, choose a digit $A$ and a defect index
$h_i\le i$. The defect covers the $h_i$ gaps immediately preceding
position $i$, and contributes
$(\sigma^{i-h_i}R_{h_i}(A))(x^{p^{i-h_i}})$. Its valuation is at
least $h_i$ and $\supp R_{h_i}(A)\subset p^{h_i}E_{c+i}$.
A connected interval of length $h$ is one in which every internal gap
is covered. Its valuation is at least $h-1$ by counting those gaps.
Cutting at all free gaps gives a unique sequence of connected intervals.
We verify the matrix multiplication rule with the shifted index sets. In a term
with total exponent $p^s u-v$ and an uncovered gap at $t$, write $e$ for the total
exponent before the gap. Every exponent after the gap is divisible by $p^t$. Thus
\[
 (e+v)/p^t\in p^{s-t}u+\ZZ^n=\beta_{c+t}+\ZZ^n .
\]
Moreover $e\in\sum_{i<t}p^i E_{c+i}$ and $v\in\inter(\mathcal P_c)$.
Adding a small open ball about $v$ in \eqref{eq:kummer-support} shows that
$(e+v)/p^t\in\inter(\mathcal P_{c+t})$. This determines a unique intermediate index.
Conversely the exponents of successive blocks telescope to the desired total.
A cut with $J_{c+t}$ empty therefore contributes zero.

Write $I_{c,h}$ for the matrix formed by extracting $x^{p^h u-v}$ from
the sum over the connected configurations starting at $c$ with length $h$,
before applying the starting coefficient twist.
The gap count and the geometric series for sequences of blocks give
\begin{equation}\label{eq:kummerinverse}
 \boldsymbol\Gamma(z)^{-1}=1-\boldsymbol I(z),\quad
 \boldsymbol I(z)=\sum_{h\ge1}\boldsymbol I_h z^h,\quad
 (\boldsymbol I_h)_{c+h,c}=\sigma^c I_{c,h},\quad
 \vp(I_{c,h})\ge h-1
\end{equation}
entrywise. Indeed, a block beginning $t$ positions later uses $\cD_{c+t+i}$ in
relative position $i$ and receives the additional twist $\sigma^t$.
All matrices act on the direct sum of the $a$ copies, of total dimension $B$.
In the determinant of $1-\boldsymbol I$ the sum of index changes of a permutation is
zero modulo $a$. Applying $\sigma^b$ shifts the copies by $b$, since the
untwisted matrices are $b$-periodic in $c$. Thus, putting $\mathcal O_b=\mathbf W(\FF_{p^b})$, for a unique $S\in1+T\mathcal O_b[[T]]$,
\begin{equation}\label{eq:kummer-degree}
 \det(1-\boldsymbol I(z))=S(z^a),\qquad \vp([T^j]S)\ge aj-B.
\end{equation}
The inequality uses at most $B$ positive-degree entries in any determinant term.

\subsection{The shift of the circular labels}
Put $L=ar$, $q=p^L$, $m=p^{L-1}$. The indexing in the following product is
important. Its factor at $i$ has label $i+L-1$ on the circle, so its digits are
taken from $\cD_{i-1}$. Set
\[
 \Psi=\prod_{i=0}^{L-1}\sum_{A\in\cD_{i-1}}
        \big((\sigma^i A)(x^{p^i})\big)^m,\qquad
 \mathcal T=\sum_{u\in\inter(m\mathcal P_{-1})\cap(\beta+\ZZ^n)}
                 [x^{(q-1)u}]\Psi.
\]
The support of $\Psi$ is contained in $m(q-1)\mathcal P_{-1}$ by
\eqref{eq:kummer-support}. Its coefficient twists after the defect expansion are
$\sigma^{i+L-1-h}$ at defect $h$. A choice of $0\le h\le L-1$
covers the preceding $h$ gaps cyclically. Fully covered configurations
are divisible by $p^L$. Rotating at an uncovered gap gives a linear
configuration: the defect in position $j$ after that gap must have
length at most $j$. Conversely a linear configuration closes with
the initial gap free, since none of its intervals crosses that gap.
For a cut at a free gap $c$ represented in $\{0,\ldots,L-1\}$, place position $j$
at label $c+j$. Write $\hat e_j=i+L-1$ for its old integral label, $h_j\le j$ for its
defect, and $w_j$ for an exponent in the defect polynomial. The twists of the
coefficients agree with $\sigma^{c+j-h_j}$ because $a\mid L$. The corresponding exponents
on the two sides of the cut are
\[
 e=\sum_j p^{\hat e_j-h_j}w_j,\qquad e'=\sum_j p^{j-h_j}w_j .
\]
We have $e\equiv p^c e'\bmod (q-1)\ZZ^n$. Since
$p^c\beta_c\equiv\beta\bmod\ZZ^n$ and $(q-1)\beta_c$ is integral, the first condition
$e\in(q-1)(\beta+\ZZ^n)$ is equivalent to $e'\in(q-1)(\beta_c+\ZZ^n)$.

For the interior condition, $p^{-h_j}w_j$ belongs to $E_{c+j}$. The two total support
polytopes obtained by multiplying these summands by $p^{\hat e_j}$ and $p^j$ are
$m(q-1)\mathcal P_{-1}$ and $(q-1)\mathcal P_c$ respectively. Given a nonzero real
linear form, a sum attains the maximum on either polytope precisely when
each summand before scaling attains its own maximum on $E_{c+j}$. All scaling
factors are positive. Existence of a supporting form at $e$ is therefore equivalent
to existence of one at $e'$. Both polytopes have full dimension. This proves the
equivalence of the two interior conditions even when some $E_{c+j}$ have smaller dimension.

After the cut the required exponent is consequently $(q-1)u$ for $u\in J_c$.
With $S_d$ the contribution to $\mathcal T$ of configurations with $d$ free gaps,
the marked-gap count gives
\[
 dS_d=r[z^L]\tr(\boldsymbol I(z)^d)\quad(d>0).
\]
Indeed, each starting index modulo $a$ occurs $r$ times and the shifted
diagonal coefficient is the trace on precisely that copy. Each
configuration with $d$ free gaps has $d$ possible cuts, and after
marking one we obtain the ordered list of its $d$ connected blocks.
In characteristic zero, $\log\det(1-\boldsymbol I)
=-\sum_{d>0}\tr(\boldsymbol I^d)/d$ by the formal trace identity.
Summing the exact marked counts before reducing gives
\begin{equation}\label{eq:kummer-marked}
 \mathcal T\equiv-r[z^L]\log S(z^a)=-[T^r]T S'(T)/S(T)\pmod{p^L}.
\end{equation}

\subsection{The character on a face}
All polytopes $\mathcal P_c$ have the same normal fan. For the face of $\mathcal P_{-1}$
given by the same exposing form as $\tau\le\mathcal P_0$, let $\Psi_\tau$ denote the
corresponding face part of $\Psi$ after scaling by $m(q-1)$. Character orthogonality
extracts exponents congruent to $(q-1)\beta$ modulo $(q-1)\ZZ^n$.
The signed sum over faces containing a point vanishes on the boundary
by the Euler relation for the interval above its minimal face.
Interior points belong only to the top face. Thus
\[
 \mathcal T=\frac{(-1)^n}{(q-1)^n}
 \sum_{\varnothing\ne\tau\le\mathcal P_0}(-1)^{\dim\tau}
 \sum_{x\in(\FF_q^\times)^n}[x]^{-(q-1)\beta}\Psi_\tau([x]).
\]
The ratio preceding the sums is one modulo $p^L$.

The face part separates into products by maximising the exposing form in every
factor. For a power factor put $y=(f_j)_{\tau_j}([x])$ and write $\sigma$ also for
the Witt Frobenius over $\FF_q$. Its contribution is
\[
 \prod_{i=0}^{L-1}(\sigma^i y)^{m d_{j,i-1}}.
\]
A zero exponent contributes one, even if the face polynomial vanishes identically.
Since $\sigma^i y\equiv[\bar y]^{p^i}\bmod p$, raising to $m$ gives equality
modulo $p^L$ with the corresponding power of the Teichm\"uller lift. The total
exponent is
\[
 m\sum_{i=0}^{L-1}p^i d_{j,i-1}=m(q-1)\theta_{j,-1}
                  \equiv(q-1)\theta_j\pmod{q-1},
\]
where $p^{L-1}\theta_{j,-1}\equiv\theta_j\bmod\ZZ$. Both exponents are positive,
so this works also for $\bar y=0$.

For a sum factor, if its face contains zero, the geometric sums of the
digits telescope modulo $p^L$ at a unit denominator: after replacing
the $m$th powers by Teichm\"uller powers the arguments run through
the successive Frobenius conjugates of the face value of $\Lambda_j$,
in cyclic order. At value one each of the $L$ digit sums is divisible by
$p$. For a face not containing zero, only the top digit is on the face,
and its orbit product is the indicator of a nonzero value. In either
case the result is $[(\bar f_j)_{\tau_j}(x)]^{q-1}$.
This proves the trace congruence by \eqref{eq:kummer-marked}.
\subsection{Rationality and the low-slope factor}
We give details since replacing signed point counts by multiplicative character
sums changes the coefficient field. Choose a common denominator $d\mid Q-1$.
On the open subset of the split torus where all face polynomials are nonzero,
take the invertible function
\[
 H_\tau=x^{-d\beta}\prod_j(\bar f_j)_{\tau_j}^{d\theta_j}.
\]
An empty open contributes zero. The finite \'etale cover $y^d=H_\tau$ has
constant group $\mu_d$. At a rational point over $\FF_q$, the $q$-power action
on a root multiplies it by $H_\tau(x)^{(q-1)/d}\in\mu_d$. Take the character
summand of the direct image of the constant sheaf giving this eigenvalue under
the chosen identification of $\mu_d$ with roots of unity in characteristic zero.
Indeed on functions on the roots the pullback by the power map sends the function
$y\mapsto\chi(y/y_0)$ to its multiple by $\chi(H_\tau(x)^{(q-1)/d})$ for a fixed
root $y_0$. The character is chosen to match the Teichm\"uller identification.
This yields exactly the summand of \eqref{eq:kummer-count}. The
Grothendieck trace formula \cite[Tag 03UY, Theorem 64.20.2]{KummerTrace}
applies to these sheaves with auxiliary prime $\ell\ne p$ containing the required
roots in $\Ql$ (one can take $\ell\equiv1\bmod d$). It gives rationality of
$\exp(-\sum_{r\ge1} C_rT^r/r)$ over the auxiliary local field.

The series has coefficients in the cyclotomic field of $d$-th roots by its
definition. A rational series over an extension of that field is rational over
the field itself. In fact its shifted coefficient sequences span a finite-dimensional
space over the extension, and the rank of their matrix, detected by finite
minors, is unchanged over the original field. The resulting linear recurrence
proves the assertion. The closed point Euler products of the character summands
have roots of unity as local eigenvalues. Hence both the series and its inverse
have integral coefficients in the chosen $p$-adic embedding. They converge for
$|T|<1$, so after cancellation all reciprocal roots and poles are integral.

The series $S$ is analytic on $|T|_p<Q$ by \eqref{eq:kummer-degree}.
The logarithmic derivative $T\,d\log(S/R)/dT$ extends to that disc
by the trace congruence. At a nonzero point a zero or pole of
$S/R$ of order $h\ne0$ would give a simple pole of this logarithmic
derivative with residue $h$ times that point. This is impossible in
characteristic zero. Hence $S/R$ is an analytic unit on that disc.
Equivalently one can cancel the finitely many linear factors of
the rational denominator by power series division at their zeros.
The Newton polygon theorem \cite{Koblitz} on each closed subdisc of
radius $\rho<Q$ in the value group gives
$|[T^i](S/R)|_p\,\rho^i\le1$ since the constant term equals one.
Taking $\rho$ up to $Q$ proves \cref{thm:kummer}.

\section{An entire series for the affine face sums}\label{sec:higher}
We need higher precision than the logarithmic derivative provides.
Our finite Cartier operators use the pole expansion of
\cite[\S2 and Appendix]{BV1}. The coefficient precision will be
proved by grouping Teichm\"uller evaluations over closed points.
\subsection{The polynomial spaces}
Use the notation of \cref{ss:alllevels}, with $c$ modulo $a$ and factor index $i$.
If some $\bar f_i$ is identically zero then all $C_r$ vanish and
$\mathcal E_Q=1$. In this case use zero transition matrices throughout.
The dimensions are still nondecreasing by translating the indices by a
lattice point of $\sum_i\Delta_i$.
Otherwise write
\[
 f_{i,c}=\sigma^c f_i,\quad F_c=\prod_i f_{i,c},\quad
 h_{i,c}=f_{i,c+1}(x^p),\quad L_{i,c}=f_{i,c}^p-h_{i,c}\in p\mathcal O[x^{\pm1}].
\]
Put $d_{i,c}=p\theta_{i,c+1}-\theta_{i,c}$ and $d_c=\min_i d_{i,c}$.
Let $V_{c,l}$ be the free module over $\mathcal O$ on the $g_{c,l}$ formal
monomials in \cref{ss:alllevels}, with exponents in $\beta_c+\ZZ^n$.
Use the operator $\mathcal C_c$ keeping the exponents in
$p(\beta_{c+1}+\ZZ^n)$ and dividing them by $p$. It satisfies
$\mathcal C_c(A(x^p)v)=A(x)\mathcal C_c(v)$ for integral exponents of $A$.

Put $t_c(H)=\lceil(H-d_c)/p\rceil$. For $0\le t\le H$ use
\[
 U_{i,c}(t,H)=\sum_{r=0}^{H-t}
 \binom{-\theta_{i,c+1}-t}{r}L_{i,c}^r h_{i,c}^{H-t-r}.
\]
The binomial coefficients are integral by continuity from
nonnegative integers. The polynomial multiplier below carries the
interior to the interior after Cartier extraction, since
$(\theta_{i,c}+H)+(d_{i,c}-H+pt)+p(H-t)=p(\theta_{i,c+1}+H)$.
\subsection{Closed points and an auxiliary determinant}
We first identify the limit without dividing any trace modulo $p$.
Fix a common large level $H$, and set $t=t_c(H)$ separately at each
transition. Define
\[
 \Phi_{c,H}=\prod_i
       \left(f_{i,c}^{d_{i,c}-H+pt} U_{i,c}(t,H)\right),
 \qquad A_{c,H}(v)=\mathcal C_c(v\Phi_{c,H}) .
\]
These are maps from $V_{c,H}$ to $V_{c+1,H}$ using the same multiplier
on all input vectors. Put
\[
 N_H=\min_{c,i}\{H-t_c(H)+1,\ d_{i,c}+(p-1)t_c(H)\}.
\]
This tends to infinity. We claim the coefficientwise congruence
\begin{equation}\label{eq:r5first}
 \det(1-TA_{a-1,H}\cdots A_{0,H})
                       \equiv\mathcal E_Q(T)\pmod{p^{N_H}}.
\end{equation}

\emph{Step 1. Trace on a face.}
First permit all points of the closed weighted polytope in each copy.
Polytopes at the different positions have the same normal fan since
each coefficient of each $\Delta_i$ is positive. A common exposing
form describes corresponding faces. A path reaching an exposed face
must have begun that step in the corresponding face by equality in
the support bound. The required part of $\Phi_{c,H}$ is obtained by
using only the matching face of each $f_i$, including in $L_{i,c}$.

For $q=Q^r$, the trace of $r$ turns on a closed face sums the
coefficients of
$\prod_{\nu=0}^{ar-1}\Phi_{\nu,H,\tau}(x^{p^\nu})$
at exponents $(q-1)u$ with $u\in\beta+\ZZ^n$. Indeed the total
support lies in $(q-1)$ times the initial weighted face, by telescoping.
If $e_\nu$ is the exponent chosen in the $\nu$th factor before
substitution, the intermediate index at step $j$ is
\[
 (u+\sum_{\nu<j}p^\nu e_\nu)/p^j
    \in p^{ar-j}u+\ZZ^n=\beta_j+\ZZ^n .
\]
The support bound places this index on the required face. Conversely the
transition equations telescope and give the stated coefficient.
By orthogonality the sum is the average on Teichm\"uller points of the
torus, with extra factor $[x]^{-(q-1)\beta}$. Alternation with signs
$(-1)^{n-\dim\tau}$ keeps exactly the interior paths, by the face Euler
relation. This argument takes place in characteristic zero.

\emph{Step 2. Weight at one closed point.}
Let $x$ have degree $e$ over $\FF_Q$. Group the $ae$ evaluations on
its orbit, including the coordinate character, into a weight $W_{x,H,\tau}$.
At degree $r=eu$ the weight is its $u$th power. For the coordinate character
this follows by adding the exponents $Q^{ej}(Q^e-1)\beta$ for $0\le j<u$.
For one factor let $y_\nu=(\sigma^\nu f_{i,\tau_i})([x]^{p^\nu})$,
with the notation $f_{i,\tau_i}=(f_i)_{\tau_i}$. These values are
Witt conjugates with cyclic indices. If their residues vanish, the
$\nu$th factor has valuation at least
$d_{i,\nu}-H+pt+H-t=d_{i,\nu}+(p-1)t$, since both $L$ and $h$
vanish modulo $p$ there. Otherwise write $y_\nu=[\bar y_\nu]z_\nu$
with $z_\nu\in1+p\mathcal O'$ in the unramified extension at $x$.
The binomial expansion gives, modulo $p^{N_H}$,
\[
 y_\nu^{d_{i,\nu}-H+pt}y_{\nu+1}^{H-t}
       (y_\nu^p/y_{\nu+1})^{-\theta_{i,\nu+1}-t}.
\]
The principal-unit part is
$z_\nu^{-\theta_{i,\nu}-H}z_{\nu+1}^{\theta_{i,\nu+1}+H}$.
This telescopes. The Teichm\"uller part equals
$[\bar y_\nu]^{d_{i,\nu}+(p-1)H}$. In the orbit product the extra
exponent $H(Q^e-1)$ vanishes on the units, and the remaining exponent
is $(Q^e-1)\theta_i$. The binomial laws on $1+p\mathcal O'$ follow
by continuity in $\ZZ_p$, valid also at two. Thus the computed closed
point weight is congruent to the exact one in \eqref{eq:kummer-count}
at degree $e$, denoted by $W_{x,\tau}$.

\emph{Step 3. Passage to coefficients.}
For $n\ge1$ write $b_m=\binom{n+m-1}{m}$. The characteristic-zero
trace identity of Step 1 gives the determinant on the left of
\eqref{eq:r5first} as
\[
 \prod_{\tau}\prod_{x}\prod_{m\ge0}
 \left(1-Q^{me} W_{x,H,\tau}T^e\right)^{(-1)^{\dim\tau}b_m}.
\]
Here $x$ runs over closed points of the full torus, with $e=\deg x$.
Indeed the sign of the averaging denominator changes the face sign
to $(-1)^{\dim\tau}$, and
$(1-Q^r)^{-n}=\sum_m b_m Q^{mr}$. The $e$ conjugates of $x$ cancel
the factor $e$ from the logarithm in degree $eu$. The same formula with
$W_{x,\tau}$ gives $\mathcal E_Q$. All factors and inverses are integral
and the products converge coefficientwise. Step 2 therefore gives
\eqref{eq:r5first} at every degree with its full precision.

By the binomial theorem and taking logarithms, we have
\begin{equation}\label{eq:rinvert}
 R(T)=\prod_{i=0}^n \mathcal E_Q(Q^iT)^{(-1)^i\binom ni}.
\end{equation}
Conversely the closed-point calculation, or the binomial series in the
logarithm, gives $\mathcal E_Q(T)=\prod_{m\ge0}R(Q^mT)^{\binom{n+m-1}m}$.
The next estimate gives the convergence on every closed disc
needed to apply this identity after clearing denominators.

\section{Finite pole matrices}\label{sec:poles}
We treat nonzero reductions of all factors. Put $K=\mathcal O[1/p]$.
Let $m$ be the number of factors. Given $\mathbf l\in\ZZ_{\ge0}^m$,
let $B_{c,\mathbf l}$ be the
$\mathcal O$-span of the fractions
\[
 \frac{x^v}{\prod_i f_{i,c}^{l_i}},\qquad
 v\in\inter\left(\sum_i(\theta_{i,c}+l_i)\Delta_i\right)
                  \cap(\beta_c+\ZZ^n).
\]

The shift $x^{\beta_c}$ is formal and common to all these fractions.
For this vector of pole orders put
\[
 W^*(\mathbf l)=\sum_i\kappa_p(l_i),\qquad
 r_{c,s}=\dim_K\sum_{W^*(\mathbf l)\le s}K B_{c,\mathbf l}.
\]
Set $r_{c,-1}=0$. Write $\eta_c(k)$ for the sum of the smallest
$k$ entries in the list with $r_{c,s}-r_{c,s-1}$ occurrences of $s$.
These lists are infinite since increasing all pole orders yields
a full-dimensional growing polytope, and each sublevel list is
finite since $\kappa_p(l)\ge l/2$. Define $\eta_c(0)=0$.

\begin{proposition}\label{thm:allcost}
For all cutoffs $s_c\ge0$ there are integral matrices of dimensions
$r_{c+1,s_{c+1}}\times r_{c,s_c}$ with cyclic determinant $D(T)$
(the determinant of one minus $T$ times the product in order starting
at copy zero) such that for every $k\ge1$
\begin{align}
 \vp([T^k]\mathcal E_Q)&\ge\sum_c\eta_c(k),\label{eq:sepval}\\
 \vp([T^k](\mathcal E_Q-D))&\ge
 \min_c\left(s_c+1+\eta_c(k-1)+\sum_{u\ne c}\eta_u(k)\right).\label{eq:seperr}
\end{align}
In particular $\mathcal E_Q$ is entire, since $\eta_c(k)/k\to\infty$.
\end{proposition}
Multiplying a numerator by $f_{i,c}$ gives the
inclusion $B_{c,\mathbf l}\subset B_{c,\mathbf l+\mathbf e_i}$ by
addition of polytopes. For $\mathbf H=(H,\ldots,H)$ the module
$B_{c,\mathbf H}$ is exactly $V_{c,H}$ divided by $F_c^H$, in the
notation of \cref{sec:higher}. Thus every finite sum of spaces can be
computed over a single denominator.
For $l\ge0$ set
\[
 t_{i,c}(l)=\left\lceil(l-d_{i,c})/p\right\rceil,\qquad
 A_{i,c}(l)=\sum_{u=0}^{l-1}\vp(\theta_{i,c}+u),\qquad
 A_c(\mathbf l)=\sum_i A_{i,c}(l_i).
\]
In the sum only $u=d_{i,c}+pv$ contribute, and each such summand is
$1+\vp(\theta_{i,c+1}+v)$. Therefore, writing $t=t_{i,c}(l)$,
\begin{equation}\label{eq:polesrec}
 A_{i,c}(l)=t+A_{i,c+1}(t).
\end{equation}
Also $A_{i,c}(H)\le H/(p-1)+O(\log(H+2))$. Indeed the numerator
of $\theta_{i,c}+u$ over a fixed denominator is a positive integer of
size $O(H+1)$, and at most $H/p^\nu+1$ numerators are divisible by
$p^\nu$. The estimate follows on summing over the possible powers.

Use the full lattice
\[
 \mathcal L_{c,H}=
 \sum_{\mathbf0\le\mathbf l\le\mathbf H}p^{A_c(\mathbf l)}B_{c,\mathbf l}
 \ \subseteq B_{c,\mathbf H}.
\]
It is free since $\mathcal O$ is a discrete valuation ring, and contains
$p^{A_c(\mathbf H)} B_{c,\mathbf H}$. We transport the high operator
$A_{c,H}$ of \eqref{eq:r5first} to rational functions by the common
denominators on source and target. This preserves the cyclic determinant.

\subsection{Changing the shifts one at a time}
Consider a generator $p^{A_c(\mathbf l)}v/\prod_i f_{i,c}^{l_i}$,
where $v$ is an admissible monomial. Write $t_i=t_{i,c}(l_i)$,
$\theta'_i=\theta_{i,c+1}$, $d_i=d_{i,c}$, and use the symbols
$L_{i,c},h_{i,c},\mathcal C_c$ of \cref{sec:higher}. The desired terms
of its image, indexed by $\mathbf t\le\mathbf b\le\mathbf H$, are
\begin{equation}\label{eq:sepoperator}
 p^{A_c(\mathbf l)}
 \frac{\displaystyle\mathcal C_c\left(v
   \prod_i f_{i,c}^{d_i-l_i+pt_i}
   \binom{-\theta'_i-t_i}{b_i-t_i}L_{i,c}^{b_i-t_i}\right)}
 {\displaystyle\prod_i f_{i,c+1}^{b_i}} .
\end{equation}
The numerator has the required support, since for the $i$th polytope
\[
 \theta_{i,c}+l_i+d_i-l_i+pt_i+p(b_i-t_i)=p(\theta'_i+b_i).
\]

The interior condition is preserved and the Cartier operator imposes
the target shift. We shall vary the scaling $A$ to improve the
valuation. The difference between any changes of shift is controlled
by a polynomial identity, which we record before making that choice.
We bound the discrepancy with the high operator uniformly in the
generator. Before applying Cartier, take a single factor and suppress
its indices. On clearing the common denominator its polynomial is
\[
 P(u)=f^{d-l+pu}\sum_{r=0}^{H-u}
     \binom{-\theta'-u}{r}L^r h^{H-u-r}.
\]
The high operator uses $u=t_c(H)$, whereas \eqref{eq:sepoperator}
comes from $u=t_i\le t_c(H)$. For $t_i\le u<t_c(H)$,
Pascal's identity and $f^p=h+L$ give exactly
\[
 P(u)-P(u+1)= f^{d-l+pu}
      \binom{-\theta'-u-1}{H-u}L^{H-u}.
\]
This term has target order $H$ in that factor and is divisible by
$p^{H-u}$, since the binomial argument is $p$-integral. Expand the
product by replacing each $P(t_c(H))$ by $P(t_i)$ and its telescoping
correction. For an unchanged factor, extract the power of $h$ through
Cartier to recover its denominator. For a corrected factor the term
has order $H$, so the loss in the target lattice is at most the
scaling exponent there at $H$.
\subsection{Iterating the pole shift}
We suppress the index of one factor and continue $c$ periodically.
Let $t_c(l)=\lceil(l-d_c)/p\rceil$ be its own shift as in
\eqref{eq:polesrec}. For this subsection it is independent of the
other factors. Define
\[
 T_{c,0}(l)=l,\qquad T_{c,j+1}(l)=t_{c+j}(T_{c,j}(l)),\qquad
 D_{c,j}=p^j\theta_{c+j}-\theta_c .
\]
Since $d_c=p\theta_{c+1}-\theta_c$ is a digit, $D_{c,j}$ is an integer
in $[0,p^j-1]$. Iterating integer division gives
\begin{equation}\label{eq:poleseq}
 T_{c,j}(l)=\left\lceil\frac{l-D_{c,j}}{p^j}\right\rceil
 =\left\lfloor\frac{l+p^j-1-D_{c,j}}{p^j}\right\rfloor.
\end{equation}
Indeed $D_{c,j+1}=D_{c,j}+p^j d_{c+j}$ and rounding up before a
further division by $p$ leaves the final ceiling unchanged. These
integers are nonnegative and are zero as soon as
$p^j\min_c\theta_c\ge l+1$. Define
\begin{equation}\label{eq:polescale}
 \mathfrak J_c(l)=\sum_{j\ge0}\lfloor T_{c,j}(l)/p\rfloor,\qquad
 \lambda_c(l)=\sum_{j\ge1} \kappa_p(T_{c,j}(l)).
\end{equation}
Both functions are nondecreasing, finite and zero at zero.

\begin{lemma}[The cost of one transition]\label{lem:potential}
For $t=t_c(l)$, $b\ge t$ and $r=b-t$ one has
\begin{align}
 \lambda_c(l)&=t+\lambda_{c+1}(t)-\lfloor t/p\rfloor
               =l/p+O(\log(l+2)),\label{eq:polescalegrowth}\\
 r+\vp\binom{-\theta_{c+1}-t}{r}+\lambda_c(l)-\lambda_{c+1}(b)
 &=\kappa_p(b)+\mathfrak J_{c+1}(b)-\mathfrak J_{c+1}(t)-\vp(r!)
 \ \ge\ \kappa_p(b).\label{eq:polecarry}
\end{align}
The implied constant can be chosen uniformly on the finite orbit.
\end{lemma}
\begin{proof}
The recursion in \eqref{eq:polescalegrowth} follows by removing the
first summand. By \eqref{eq:polesrec},
$A_c(l)=\sum_{j\ge1}T_{c,j}(l)$, so
\[
 \lambda_c(l)=A_c(l)-\mathfrak J_c(l)+\lfloor l/p\rfloor,\qquad
 A_c(l)-\mathfrak J_c(l)
 =\sum_{j\ge0}\bigl(T_{c,j+1}(l)-\lfloor T_{c,j}(l)/p\rfloor\bigr).
\]
Each difference is zero or one and there are $O(\log(l+2))$
possibly nonzero summands. This proves the growth estimate.
The binomial has valuation
$A_{c+1}(b)-A_{c+1}(t)-\vp(r!)$. Substituting
$\lambda_c(l)=t+A_{c+1}(t)-\mathfrak J_{c+1}(t)$ gives the equality in
\eqref{eq:polecarry}. By \eqref{eq:poleseq} the $j$th summand of
$\mathfrak J_{c+1}(x)$ has the form $\lfloor(x+e)/p^{j+1}\rfloor$ with $e$
independent of $x$. Its increment from $t$ to $b$ is at least
$\lfloor r/p^{j+1}\rfloor$. Summation gives $\vp(r!)$ as required.
\end{proof}

\subsection{Controlling the high operator at two}
There is one additional issue. If $p=2$, the estimate
$H-t_c(H)-\lambda_{c+1}(H)$ for a shift correction need not grow.
We modify the lattice at large orders while fixing every requested
finite set of terms.

\begin{lemma}\label{lem:taper}
Fix $N\ge1$ and a finite set of orders. For all sufficiently large
integers $L$, put
\[
 \lambda_c^{[L]}(l)=\lambda_c(l)-
        \left\lfloor\frac{\max(0,\lambda_c(l)-L)}4\right\rfloor .
\]
These exponents are nonnegative, nondecreasing and unchanged on the
specified orders. Replacing $\lambda$ by $\lambda^{[L]}$ on the left
of \eqref{eq:polecarry} preserves the lower bound $\min(\kappa_p(b),N)$.
For fixed $L$ one has, uniformly over the orbit,
\[
 H-\lceil H/p\rceil-\lambda_{c+1}^{[L]}(H)
 \ \ge\ (1-7/(4p))H-O_L(\log(H+2)).
\]
\end{lemma}
\begin{proof}
Only a reduction in the source exponent can weaken the estimate.
That reduction is at most $\lambda_c(l)/4$. Since $l\le pb+p-1$,
\eqref{eq:polescalegrowth} gives $\lambda_c(l)\le b+O(\log(b+2))$.
Thus the modified left side is at least
$b/4-O(\log(b+2))$, independently of $L$. Above a fixed threshold
in $b$ this is at least $N$. Below that threshold $l$ belongs to
a finite set, so we can take $L$ large enough to leave it and all
specified orders unchanged. Monotonicity follows since increasing
$\lambda_c$ by one increases the subtracted integer by at most one.
Finally $\lambda^{[L]}_{c+1}(H)\le 3\lambda_{c+1}(H)/4+L/4+1$.
This gives the last estimate, whose linear coefficient is positive
also at $p=2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:allcost}]
Restore the factor indices. For given $N$ and $s_c$ take $L$ as in
\cref{lem:taper}, the same for all factors, leaving unchanged all
coordinates of the retained labels in every copy. This is a finite
set since $\kappa_p(b)\ge b/2$. In place of $\mathcal L_{c,H}$ use
\[
 \mathcal L^{[L]}_{c,H}=
 \sum_{\mathbf0\le\mathbf l\le\mathbf H}
 p^{\sum_i\lambda^{[L]}_{i,c}(l_i)} B_{c,\mathbf l}.
\]
This is a full lattice by the diagonal box. Use the same new source
exponent in \eqref{eq:sepoperator}. For a term of order $\mathbf b$
the target divisibility in this lattice is at least
\[
 \sum_i\min(\kappa_p(b_i),N)\ \ge\ \min(W^*(\mathbf b),N).
\]
Here each $L_{i,c}$ in \eqref{eq:sepoperator} contributes a factor
of $p$ and the remaining scalar calculation is \cref{lem:taper}.

In the shift comparison of \cref{sec:poles}, the common high shift
is at most $\lceil H/p\rceil$. A corrected factor thus contributes
at least $H-\lceil H/p\rceil-\lambda^{[L]}_{i,c+1}(H)$ powers
of $p$, ignoring the nonnegative source exponent on that factor.
Uncorrected factors give nonnegative costs as just proved.
Take $H$ large after $L$ so that every correction costs at least $N$,
$N_H\ge N$ in \eqref{eq:r5first}, and every retained box fits.
The high operators then preserve the new lattices.

Choose bases from the displayed generators by choosing bases modulo
$p$ in the lattices and lifting. On each fixed basis vector keep only
terms of \eqref{eq:sepoperator} with $W^*(\mathbf b)\le s_{c+1}$,
using the modified scaling in the source. Extending linearly defines
a map without requiring consistency between presentations of a vector. The image at copy $c$ belongs to the intersection
of its lattice with the span of the boxes of cost at most $s_c$.
This intersection is saturated of rank $r_{c,s_c}$. Restricting to
these intersections preserves the cyclic determinant, since the induced endomorphism on the initial quotient vanishes. In each minor
of the full matrices we can ignore corrections and terms of cost at
least $N$ modulo $p^N$. For the remaining independent columns entering
copy $c$, at most $r_{c,h}$ have cost at most $h$, since they lie
in the span defining that rank. Their total cost for a minor of
order $k$ is at least $\eta_c(k)$. If one of these terms was
discarded, the cost at that copy is at least
$s_c+1+\eta_c(k-1)$. Cauchy--Binet and \eqref{eq:r5first} now give
\eqref{eq:seperr} with the right side capped at $N$ and, by allowing $N$ to grow, \eqref{eq:sepval}.
In fact the precision cap can be removed even for overlapping boxes.
Write $M(k)$ for the right side of \eqref{eq:seperr},
and put $d=\min_c r_{c,s_c}$. Construct the matrices once with
\[
 N\ge\max\bigl(\{1\}\cup\{M(k):1\le k\le d\}\bigr).
\]
This gives the uncapped bound through degree $d$. Beyond degree $d$
the determinant coefficient is zero for every choice of $N$,
since a minor of the requested size cannot pass through the
smallest copy. For each such $k$ take a fresh precision at least
$M(k)$ to prove the bound on $\mathcal E_Q$ itself. Hence it holds
for the original matrices in all degrees.

\end{proof}
\begin{corollary}\label{thm:commonminor}
Let $h_c$ be the minimum of $W^*(\mathbf l)$ among boxes
$B_{c,\mathbf l}\ne0$. Every reciprocal zero and pole of $R$ has
normalised slope at least $\sum_c h_c/a$.
\end{corollary}
\begin{proof}
Set $\mathcal S(k)=\sum_c\eta_c(k)$ and $h=\sum_c h_c$.
Since $\mathcal S(k)\ge kh$, the bound \eqref{eq:sepval} implies
that the constant coefficient of $\mathcal E_Q$ dominates strictly
on $|T|_p<p^h$. All the shifted series in \eqref{eq:rinvert} are
therefore analytic units on that disc.
\end{proof}
\section{Projective Kummer factors of the face product}
\label{sec:projective}
The projective sums have a useful feature. With transverse boundary
divisors, the factors entering the face product are all polynomials
with the same sign convention. Thus the lower bounds of
\cref{thm:commonminor} apply to their individual reciprocal roots.
We give the geometric argument separately because the affine
and toric estimates above did not assume transversality.

\subsection{Nontrivial characters along the boundary}
We first prove the all-nontrivial assertion of \cref{thm:projective}.
This is the clean-extension argument for Kummer sheaves, related
to Katz's cohomological calculation for the more specialised
character data in \cite[Theorem~7]{KatzProjective}. Take
$\ell\ne p$, use coefficients in $\overline{\QQ}_\ell$ and fix
an identification of the character values with roots of unity
there. All cohomology groups below are geometric. Let
$U=X\setminus D$ and $j:U\hookrightarrow X$. The open $U$ is affine
since it is a closed subscheme of the principal affine open
$D_+(\prod_i f_i)$ in projective space.

Choose a generator $\omega$ of the characters of $\FF_Q^\times$,
write $\chi_i=\omega^{k_i}$, $0<k_i<m=Q-1$, and put
$w=\sum_i k_i d_i/m\in\ZZ$. The equation
\[
 z^m=\prod_i f_i^{k_i}
\]
in the line bundle $\mathcal O_X(w)$ over $U$ gives a finite
\'etale $\mu_m$-torsor $\pi:Y\to U$. The rank-one summand
$\mathcal L$ of $\pi_*\overline{\QQ}_\ell$ corresponding to
$\omega$ is taken with the convention that geometric Frobenius
has trace the prescribed character. Indeed on a local trivialisation
the ratio of a $Q^r$th power of a lift to the lift itself is the
norm of the right side, since $(Q^r-1)/m=1+Q+\cdots+Q^{r-1}$.
The permutation representation and its inverse characters allow
the stated convention. This proves the trace description in all
degrees. The sheaf has finite monodromy and is pure of weight zero.

We check the canonical isomorphism
\begin{equation}\label{eq:cleanKummer}
                   j_!\mathcal L\simeq Rj_*\mathcal L .
\end{equation}
At a geometric boundary point the divisors through it are given
by part of a system of \'etale coordinates, by the smoothness
and codimension assumptions. Unit factors acquire $m$th roots
\'etale locally. Thus the local system there is the exterior
product of nontrivial Kummer systems on the punctured coordinates
and the constant system in the remaining directions. For one
punctured coordinate the derived direct image has zero stalk at
the origin in each nontrivial character. To see this, take the
finite map $z\mapsto z^m$ on the affine line. The direct image on
the punctured line splits into the character sheaves. By finite
proper base change the sum of their derived stalks at zero is
the cohomology of the punctured strict local trait upstairs.
Its only nonzero groups are $\overline{\QQ}_\ell$ in degree zero
and $\overline{\QQ}_\ell(-1)$ in degree one, by localisation and
purity for the smooth divisor. The deck group acts trivially on
both, since it fixes the origin and preserves its divisor class.
Thus every nontrivial summand vanishes. The K\"unneth formula on
the coordinate product and \'etale base change give the same
vanishing at every boundary point, proving \eqref{eq:cleanKummer}.

Properness of $X$ gives $H_c^i(U,\mathcal L)=H^i(U,\mathcal L)$.
The right side vanishes for $i>d$ by affine vanishing
\cite{ArtinAffine}, applied for instance on $Y$ at finite
$\ell$-power coefficients and then by finiteness and passage to
the limit. The same applies to the dual system. Poincar\'e
duality therefore gives vanishing of the left side for $i<d$.
By the weight bounds of \cite[3.3]{WeilIIPoles}, the common
group in degree $d$ has weights at most $d$ on the compactly
supported side, and at least $d$ by duality and the same bound
for the dual system. It is pure of weight $d$.

For the dimension, every nonidentity deck transformation is fixed
point free and has order prime to $p$. The finite-order trace
formula \cite[Theorem~3.2]{DLPole} gives zero alternating trace
on $H_c^*(Y,\overline{\QQ}_\ell)$ for each such transformation.
Consequently the virtual representation is a multiple of the
regular representation. Its invariant multiplicity is $\chi_{\mathrm{cpt}}(U)$
by finite \'etale descent, so every character has this same
alternating multiplicity. In particular
$\dim H_c^d(U,\mathcal L)=(-1)^d\chi_{\mathrm{cpt}}(U)$. The trace formula
\cite{KummerTrace} identifies $P_X$ with the characteristic
determinant on this group, proving the all-nontrivial assertion.

\subsection{Deleting the trivial characters}
Let $A$ be the set of nontrivial indices and $B$ its complement.
For $I\subseteq B$ put $X_I=\bigcap_{i\in I}D_i$, $X_\varnothing=X$,
and $U_I=X_I\setminus\bigcup_{i\in A}D_i$. Use only the characters
in $A$ in forming $L_{X_I,A}$. Empty strata give a factor one.
Inclusion and exclusion on the zero sets of the trivial characters
gives
\begin{equation}\label{eq:trivialstrata}
 P_X(T)=\prod_{I\subseteq B} P_{X_I,A}(T),\qquad
 P_{X_I,A}=L_{X_I,A}^{(-1)^{d-|I|+1}},\qquad
 \deg P_{X_I,A}=|\chi_{\mathrm{cpt}}(U_I)|.
\end{equation}
Indeed the sign $(-1)^{|I|}$ of inclusion and exclusion changes
the exponent $(-1)^{d+1}$ to the one for dimension $d-|I|$.
Each nonempty stratum satisfies the hypotheses just proved and
has weight $d-|I|$, meaning absolute value $Q^{(d-|I|)/2}$.
Also $\chi_{\mathrm{cpt}}(U_I)=(-1)^{d-|I|}|\chi_{\mathrm{cpt}}(U_I)|$. Additivity now
gives the total degree $|\chi_{\mathrm{cpt}}(X\setminus D)|$. This completes
the projective polynomial assertion, including the reduction from
nontrivial to mixed characters in \cite[\S2]{ASprojective}.

\subsection{A product over coordinate subspaces}
For the moment take the entire projective space $\PP^N$ with
$N\ge1$ and a list of forms satisfying the character relation.
Use the dehomogenisations $f_i(1,x_1,\ldots,x_N)$, the simplices
$\Delta_i=d_i\operatorname{conv}(0,\mathbf e_1,\ldots,\mathbf e_N)$
and $\beta=0$. For each nonempty $I\subseteq\{0,\ldots,N\}$ let
$\PP_I$ denote the coordinate subspace supported on $I$. Put $q=Q^r$.
The character sum $S_r^\circ(\PP_I)$ is restricted to its open
coordinate torus. The face with vertices indexed by $I$ contributes
\[
 (-1)^{|I|-1}(q-1)^{N+1-|I|} S_r^\circ(\PP_I)
\]
to $C_r$. Indeed on this face every form restricts to its
homogeneous part supported on $I$. The map from the full torus
to the open coordinate torus is surjective with fibres of size
$(q-1)^{N+1-|I|}$. If $0\notin I$, changing the common scale on
the selected coordinates does not change the product of the
characters. Vanishing restrictions also satisfy the formula.

Substitute
$S_r^\circ(\PP_I)=\sum_{\varnothing\ne J\subseteq I}
(-1)^{|I|-|J|}S_r(\PP_J)$. The sum of the resulting powers of
$q-1$ over $I\supseteq J$ is $q^{N+1-|J|}$. Thus
\begin{align}
 C_r&=\sum_{\varnothing\ne J}(-1)^{|J|-1}q^{N+1-|J|}
                        S_r(\PP_J),\nonumber\\
 R(T)&=\prod_{\varnothing\ne J}
 L_{\PP_J}(Q^{N+1-|J|}T)^{(-1)^{|J|}} .\label{eq:projectivefaces}
\end{align}
This is a formal identity without a smoothness condition. If the
forms meet transversely on each $\PP_J$ in the stated sense,
every factor in \eqref{eq:projectivefaces} is a polynomial since
$\dim\PP_J=|J|-1$.

\begin{proof}[Proof of the slope bound in \cref{thm:projective}]
If $N=0$ then $D_c'\ge1$ is integral and the bound is zero.
The assertion follows directly from the point sum. Assume $N>0$.
Apply the preceding construction to the combined list of $f_i,G_j$
in the theorem. If necessary extend the finite field to
$\FF_{Q^t}$ and choose coordinates over that extension so that
every coordinate subspace meets every smooth intersection of the
list transversely or misses it. Such coordinates exist. Over the
algebraic closure, Bertini's smooth hyperplane theorem gives a
nonempty open set of hyperplanes transverse to each of the finitely
many smooth intersections, also avoiding any zero-dimensional
ones. Choose successive hyperplanes with the same requirement on
all the intersections formed so far and keep their defining linear
forms linearly independent. All choices are defined over some
finite extension. Characters extend by norm and their relation
is preserved.

By \eqref{eq:projectivefaces} the full-space polynomial divides
$R$. By \eqref{eq:trivialstrata} the polynomial $P_X$ for the
original forms on $X$ divides that full-space polynomial, by
grouping the factors whose deleted set contains every $G_j$.
Here all products and $P_X$ are taken over the chosen extension.
In fact the reciprocal roots of $P_X$ are among those of
$\mathcal E_{Q^t}$, since the latter is the product of the
nonnegatively shifted polynomial factors of $R$, including $R$
itself. Consequently any degree-$k$ coefficient of $P_X$ over
this extension has valuation at least $\mathcal S(k)$ computed
there. Indeed the lower polygon with ordinates $\mathcal S(k)$
is convex, so the sum of the first $k$ valuations of reciprocal
roots of $\mathcal E_{Q^t}$ is at least $\mathcal S(k)$ by the
Newton polygon theorem. Selecting a subset can only increase this
sum when the coefficient exists.

For the first slope we can dispense with all rank computations.
Each $D_c'$ is integral by the character relation in the cyclic
character group, which persists on applying inverse $p$-powers.
A box contains an interior lattice point exactly when
\[
                  D_c'+\sum_i d_i l_i\ge N+1 ,
\]
since the least sum of $N$ positive integer coordinates is $N$.
The function $\kappa_p$ is nondecreasing and subadditive by the
floor formula. The cheapest solution therefore puts all the needed
order on a factor of largest degree. This gives exactly the summand
in \eqref{eq:projectivebound} as $h_c$. Over the extension the
list repeats $t$ times, so its average is unchanged.
The reciprocal roots of $P_X$ over the extension are the $t$th
powers of the original ones by the trace formula, and their
normalised slopes are unchanged. Apply \cref{thm:commonminor}.

\end{proof}

\section{The averaged polygon for projective character sums}\label{sec:R7hodge}
We first fix the sign by a point count. The proof then separates
two issues. A simultaneous root construction gives good reduction
and identifies the logarithmic filtration. Weak admissibility on
a sum of character spaces gives the averaged bound.

\subsection{Which character enters the polygon?}
We refer specifically to arXiv:1103.5513v1, equations (1.1)--(1.3),
the convention at the beginning of Section~3 and Conjecture~3.1.
There $\omega(x)$ reduces to $x$ and the exponent defining the
character is negative. The following computation concerns the
printed combination of conventions. It makes no assertion about
a formulation with inverse characters or reversed Hodge indices.

\begin{proposition}\label{prop:R7sign}
For every prime $p\equiv1\bmod3$, take $X=\PP^1$ over $\FF_p$,
the forms $X_0,X_1,X_1-X_0$ and all three characters
$\omega^{-(p-1)/3}$. The polynomial $P_X$ has its only slope
equal to zero. The polygon $g_e$ for $e=(1/3,1/3,1/3)$ has
its only slope equal to one.
\end{proposition}
\begin{proof}
The three points are distinct, the product character is trivial
and the degree of $P_X$ is one by \cref{thm:projective}.
Put $m=(p-1)/3$. The point at infinity contributes zero. The
linear coefficient of $P_X$ is $S_1(X)$ since $d=1$. Modulo $p$,
\[
 S_1(X)\equiv \sum_{t\in\FF_p}t^{2m}(1-t)^{2m}
           =-(-1)^m\binom{2m}{m}\ne0 .
\]
Indeed the only positive multiple of $p-1$ in the interval
$[2m,4m]$ is $3m$ and $2m<p$. At $p=7$ the sum is $1$ modulo $7$.
On the other hand $w_e=1$ and
$\Omega^1_{\PP^1}(\log D_0)=\mathcal O(1)$, so
$h^0(e)=h^1(\mathcal O(-1))=0$ and
$h^1(e)=h^0(\mathcal O)=1$. The orbit has length one.
For $1-e$ the two numbers are reversed. If a positive
codimension embedding is desired, use a line in $\PP^2$ and
extend the three forms linearly. All the computations on $X$
remain unchanged.
\end{proof}

\subsection{A simultaneous cover with good reduction}
We prove \cref{thm:R7hodge}. Set $m=Q-1$ for the remainder of
the section. Let the unramified ground ring have residue field of
order $q=Q^t$, increasing $t$ if necessary. This preserves the
normalised Newton polygon, since $P_X$ is already a polynomial by \cref{thm:projective},
the characters extend by norm and
the reciprocal roots are raised to the $t$-th power. The fractions
$\theta_i$ are unchanged. Choose projective coordinates so the
coordinate hyperplanes meet all intersections on $X$ transversely,
including their intersections with the other chosen hyperplanes.
This is possible over a finite extension by successive hyperplane
sections over the algebraic closure, also avoiding all zero-dimensional
strata. Lift the change of coordinates. The transversality holds
on the relative model by properness and the Jacobian criterion.

Pull the model back along
$[x_0:\cdots:x_N]\mapsto[x_0^m:\cdots:x_N^m]$.
On the pullback take the simultaneous equations
\[
                   y_i^m=f_i(x_0^m,\ldots,x_N^m)
\]
in the line bundles $\mathcal O(d_i)$, with the lifted sections
understood. Write $\pi:Y\to X$ for the composite, also using
these letters after base change. It is finite locally free.
In a coordinate chart $x_j\ne0$ trivialise by $x_j$ and its
$d_i$-th powers. The equations adjoin $m$-th roots of every
coordinate ratio and of every dehomogenised $f_i$. At any point
the vanishing right sides are distinct members of a relative
coordinate system by transversality. The other roots are \'etale.
Replacing these coordinates by their roots shows that $Y$ is
smooth and proper over the ground ring, without a connectedness
requirement.

The acting finite group is
\[
 A=(\mu_m^{N+1}\times\mu_m^r)/
       \{(\lambda,\ldots,\lambda;\lambda^{d_1},\ldots,\lambda^{d_r})\},
\]
where $r$ is the number of forms. Its elements multiply the $x_j$
and $y_i$ respectively. The group has order prime to $p$ and is
split over the ground ring. On each chart the group acts by
independent multiplications on the displayed roots. For $\rho$ in
the stated orbit use the eigenspace for pullback with character
$\xi_\rho$ trivial on the first coordinates and
$\prod_i\zeta_i^{m\rho_i}$ on the second. It is well defined
since $w_\rho$ is integral. In particular we use pullback of
functions, so a root coordinate has character $\zeta$ under
$y\mapsto\zeta y$.

\subsection{The two realisations of a character space}
Over a geometric point of $X$ the reduced fibre is a transitive
$A$-set. Its space of functions has a $\xi_\theta$-line precisely
when all $f_i$ are nonzero. In fact each vanishing $f_i$ gives a
stabiliser acting nontrivially through $\xi_\theta$, whereas the
coordinate stabilisers act trivially. At a point rational over
$\FF_{q^s}$ the pullback by the $q^s$-power map on that line has
eigenvalue
\[
 \prod_i \big[ f_i(x)^{(q^s-1)/m}\big]^{m\theta_i}.
\]
Use dehomogenised functions here. To verify the formula choose
one lift of the point. Its image differs from it by a deck
element whose $i$-th root coordinate is
$y_i^{q^s-1}=f_i(x)^{(q^s-1)/m}$. A function transforming by
$\xi_\theta$ multiplies by the character of this element.
The expression is exactly the original character sum integrand
extended by norm, also on the auxiliary coordinate hyperplanes.

On the \'etale side, finite pushforward has no higher terms.
The eigensheaf just computed is extension by zero of the Kummer
sheaf of \cref{eq:cleanKummer}. This follows also on each chart
by sending the separate roots to their product with exponents
$m\theta_i$. Thus only degree $d$ contributes by affine vanishing
and duality as above. The characteristic polynomial in the convention
$\det(1-TF)$ of the $q$-power Frobenius on this part is the
polynomial $P_X$ after extension of the ground field. The same
is true for crystalline cohomology after inverting $p$. Indeed
the K\"unneth projectors of Katz--Messing \cite{KatzMessing}
are common algebraic projectors for the two theories. Compose
each with a deck transformation and a Frobenius power. Its
alternating trace is the intersection number of the resulting
correspondence with the diagonal in both theories. Sum with the
coefficients of the character projector, using the same abstract
roots of unity in both realisations. This gives equality of all
traces degree by degree, including the zeroth power for dimensions.
The argument applies to each $\rho$.

On the characteristic-zero fibre one has
\begin{equation}\label{eq:R7eig}
 (\pi_*\Omega^j_{Y_0})_{\xi_\rho}
   \simeq \Omega^j_{X_0}(\log D_0)
                            \otimes\mathcal O_{X_0}(-w_\rho).
\end{equation}
For functions a generator in chart $x_l\ne0$ is
$\prod_i(y_i/x_l^{d_i})^{m\rho_i}$. On a change of chart its
transition is the negative $w_\rho$ power of the transition on
the original projective coordinates. For a local equation
$v^m=t$ with exponent $0<k<m$, the eigendifferential
$v^{k-1}dv$ is $v^k\,d\log t/m$. At an auxiliary coordinate
the exponent is zero, so the invariant differential is generated
by $v^{m-1}dv=dt/m$. Taking wedges in independent coordinates
gives exactly \eqref{eq:R7eig}, with no logarithmic poles for the
auxiliary hyperplanes. Equivalently multiply the pulled back log
forms by the local function generator, which also verifies gluing.

Hodge--de Rham degeneration for the smooth proper generic fibre,
finite pushforward and the comparison for good reduction
\cite{Tsuji} identify the Hodge multiplicities in degree $d$
with $h^j(\rho)$. In particular each list has length
$|\chi_{\mathrm{cpt}}(X\setminus D)|$. The corresponding sheaf cohomology
groups in total degree different from $d$ vanish because the
entire character part there vanishes.

\subsection{Why the average is pointwise}
In this geometric calculation let $b=at$ be the absolute residue degree
of the enlarged field. The orbit length will be denoted by $l$.
Use the unramified coefficient field
$K=\mathbf W(\FF_q)[1/p]$. On crystalline cohomology let $\varphi$ be
absolute semilinear Frobenius. By functoriality it commutes with
each deck pullback as an additive map. Hence it takes the
$\xi_\rho$-space isomorphically to the
$\xi_{\{p\rho\}}$-space, by semilinearity on its eigenvalues.
The Hodge filtration splits across the eigenspaces since all deck
maps lift. Their sum over the distinct orbit is a filtered
$\varphi$-stable summand. It is weakly admissible. Indeed the entire
cohomology is so by crystalline comparison and
\cite[\S5.5.3(i)]{FontaineWA}, and both this summand
and the sum of the remaining characters satisfy the subobject
inequality, forcing equality of total degrees for each.

The Newton slopes of $\varphi^b$
divided by $b$ are identical on the $l$ components since the
isomorphisms above preserve valuations. Write $N(x)$ for the
polygon on one component. At any break of $N$ of abscissa $k$,
take in each component the sum of the generalised slope spaces
for its $k$ smallest slopes. These spaces are defined over $K$ by
grouping polynomial factors according to valuation. The sum $B$
over the orbit is $\varphi$-stable. With the induced filtration,
\[
 lN(k)=\frac1b v_p\det(\varphi^b\mid B)
      \ \ge\ t_H(B)
      \ \ge\ \sum_{\rho\ {\mathrm{in\ orbit}}}g_\rho(k).
\]
Here $t_H$ is the sum of the filtration indices with multiplicity.
For the second inequality a $k$-plane meets every filtration step
in dimension at least $k$ minus the codimension of that step, or
zero if larger. Summing these nonnegative bounds gives the sum
of the $k$ smallest indices. At the right endpoint both inequalities
are equalities. Between breaks the Newton polygon is linear and
the averaged polygon convex, so the comparison holds throughout.
Since $l$ divides $a$, division by $l$ is precisely the average
in \cref{thm:R7hodge}.

For a smooth complete intersection lift the coefficients of its
defining regular sequence and the given homogeneous forms over
the Witt ring. The relative Jacobian criterion along the special
fibre and properness give a smooth lift with all the required
intersections. Over characteristic zero the tuples of these
degrees satisfying the smooth intersection conditions form a
nonempty open in a product of coefficient spaces, hence connected.
The simultaneous construction works locally on this open using
transverse coordinates, which remain transverse in a neighbourhood.
For a smooth proper family in characteristic zero the Hodge ranks
are locally constant, and so are the ranks of the character
idempotents on each Hodge bundle. Formula \eqref{eq:R7eig} identifies
these ranks independently of the auxiliary hyperplanes. This
proves independence of the lift and completes the proof of
\cref{thm:R7hodge}.

Serre duality and the perfect wedge pairing of logarithmic forms
also give $h^j(1-\rho)=h^{d-j}(\rho)$ since
$\Omega^d(\log D_0)=\omega_{X_0}(D_0)$ and
$w_\rho+w_{1-\rho}=\sum_i d_i$. Thus the sign change may be
expressed by reversing the Hodge indices. If the orbit already
contains the negative of the character, the two averages coincide.
This includes the quadratic characters of the reciprocal example.
The calculation on the projective line shows why that symmetry
cannot be presumed in general.

\subsection{Computing the Hodge input from degrees}
An explicit expression avoids computing differentials on the
auxiliary cover. Suppose the complete intersection has defining
degrees $b_1,\ldots,b_c$ in $\PP^N$. Extend binomial coefficients
in the upper argument by the falling factorial formula.
On Laurent monomials define the linear functional
\[
 \mathcal J(Z^v)=\sum_{I\subseteq\{1,\ldots,c\}}(-1)^{|I|}
       \binom{N-v-\sum_{i\in I}b_i}{N}.
\]
With $w=w_\rho$ we obtain the following finite recipe.

\begin{corollary}\label{cor:R7recipe}
The multiplicity of slope $j$ in $g_\rho$ is
\[
 (-1)^{d-j}\mathcal J\left(
 Z^w[t^j]\,
 \frac{(1+tZ)^{N+1}(1+t)^{r-1}}
 {\prod_{i=1}^c(1+t Z^{b_i})\prod_{i=1}^r(1+t Z^{d_i})}
 \right).
\]
\end{corollary}
\begin{proof}
Represent $\mathcal O_{X_0}(-1)$ by $Z$. The Koszul resolution of
the complete intersection gives the stated functional as the
Euler characteristic. In the Grothendieck group of the smooth
generic fibre the Euler sequence and the conormal sequence give
the cotangent class $(N+1)Z-1-\sum_i Z^{b_i}$.
Logarithmic residues add $\sum_i(1-Z^{d_i})$, by the exact
sequence for each divisor. The generating series of exterior
powers is multiplicative in exact sequences and sends $Z^v$ to
$1+tZ^v$. This gives the rational expression read as a power
series at zero. The twist accounts for $Z^w$. The vanishing
outside total degree $d$ established after \eqref{eq:R7eig}
turns the signed Euler characteristic into the desired dimension.
\end{proof}

For three linear forms on the line the formula gives
$(h^0,h^1)=(w-1,2-w)$. It agrees with the complementary exponent
used for the bound attributed to Dollarhide in
\cite[Theorem~4.7]{ASprojective}. Inserting the three linear
degrees in Proposition~5.2 and (5.3) there gives
$k^0(w)=w-1$ and $k^1(w)=2-w$. In this example the discrepancy
occurs in the identification of gradings following that theorem.
The bound with the complementary exponent passes the test.

\section{From filtered Cartier matrices to projective polygons}
\label{sec:R8vertex}
There are two sources of auxiliary factors in the affine determinant.
The defining equations of $X$ remove closed sets from the ambient
space. The faces of the simplex also introduce coordinate
subspaces with Tate shifts. We undo both operations before testing
contact. This permits equations of arbitrary incidence away from
$X$ and avoids estimating zeros and poles separately.

\subsection{Two inversions}
Let $I=\{0,\ldots,N\}$ and $\varnothing\ne J\subseteq I$. Write
$n_J=|J|-1$, $\ell_J=N-n_J$, and let $P_{J,B}$ be the series
$L_{\PP_J}^{(-1)^{n_J+1}}$ for the enlarged list indexed by $B$
in \eqref{eq:A8}. At this stage even mixed characters are allowed.
Write $R_{J,B},E_{J,B}$ for the face series $R$ and the entire
series $\mathcal E_Q$ on this subspace. Dehomogenise at the first
coordinate in $J$, using full simplices of the prescribed degrees
even if coefficients vanish. A factor vanishing identically on
the subspace makes all counts there zero, and we set all three
series to one. For $n_J=0$ set all three to $1-wT$ with $w$ the
summand at that point. Its extension-field summand is $w^r$.

\begin{lemma}\label{lem:R8double}
There is an identity of formal power series
\begin{align}
 P_X(T)&=\prod_{B,J}\prod_{j=0}^{n_J}
       E_{J,B}(Q^{\ell_J+j}T)^{\epsilon_{B,J,j}},
       \label{eq:R8double}\\
 \epsilon_{B,J,j}&=(-1)^{N-d+|B|+\ell_J+j}\binom{n_J}j .\nonumber
\end{align}
When $P_X$ is a polynomial, clearing denominators gives an identity
of entire series.
\end{lemma}
\begin{proof}
The indicator of $X$ is the product over $j$ of one minus the
trivial character evaluated on $G_j$, including its value zero
at zero. Expanding gives
$P_X=\prod_B P_{I,B}^{(-1)^{N-d+|B|}}$. The count in
\eqref{eq:projectivefaces} uses no incidence hypothesis and yields
\[
 R_{J,B}(T)=\prod_{\varnothing\ne L\subseteq J}
                 P_{L,B}(Q^{|J|-|L|}T).
\]
Substitute $Q^{\ell_J}T$ and multiply with exponents $(-1)^{\ell_J}$.
For a fixed $L$ the argument is always $Q^{\ell_L}T$ and its exponent
is zero unless $L=I$, when it is one. Now apply \eqref{eq:rinvert}
in dimension $n_J$ to get \eqref{eq:R8double}. The last claim follows
from the convergence of every factor on each closed disc after
cross multiplication.
\end{proof}

\subsection{The first strip without pole matrices}
Write $\mathcal U=1+QT\mathcal O[[QT]]$, a multiplicative group
of series. All $E_{J,B}$ are integral with constant term one, so
the terms of \eqref{eq:R8double} with positive shift belong to
$\mathcal U$, including their inverses. We claim
\begin{equation}\label{eq:R8strip}
                    A_X/P_X\in\mathcal U .
\end{equation}
Indeed for $J=I$ and $N>0$ put
$S_B(z^a)=\det(\boldsymbol\Gamma_B(z))^{-1}$. The assertion
$S_B/R_{I,B}\in\mathcal U$ is precisely \cref{thm:kummer}. Equation \eqref{eq:rinvert}
puts $E_{I,B}/R_{I,B}$ in the same group. This proves the claim
for $N>0$. For $N=0$ use $S_B=1-wT$ as the point convention
in \eqref{eq:A8}.

Now assume the hypotheses of \cref{thm:R7hodge}.
For every $k$ in the first assertion of \cref{thm:R8vertex},
the terms of the coefficient of $A_X-P_X$ in \eqref{eq:R8strip}
have valuations bounded below by
\[
      aH(k-i)+ai>aH(k)\qquad(1\le i\le k).
\]
Here the left slopes of $H$ through index $k$ are strictly below one.
All these bounds are integers, since $aH(k)$ is an orbit sum.
This proves the congruence. At an interior break of $H$, equality
of the lower convex hull with $H$ forces a coefficient point on
that break. Indeed any chord across the break lies strictly above
it. This proves the residue test, with no such converse required
at a nonvertex. To compute the test at $k$, truncate the determinants
and their unit inverses through $z^{ak}$ modulo $p^{aH(k)+1}$.
The resulting residue is independent of the lifts, equations
and coordinates for fixed geometric summand.

For a rational $x<1$, the terms of positive degree of
$U(p^{-ax}Z)$ for $U\in\mathcal U$ have positive valuation.
Thus at slope $x$ the least valuation and all terms attaining it
agree for the scaled series $A_X$ and $P_X$. Terms of $A_X$ past
degree $m$ can never attain that minimum. Consequently the finite
truncation of $A_X$ gives all slopes strictly below one. For
example, retaining its coefficients modulo $p^{am+1}$ suffices,
since the constant coefficient is one.

The clean extension in \eqref{eq:cleanKummer} and Poincar\'e
duality pair the reciprocal roots $\alpha$ for the given list
with $Q^d/\alpha$ for the inverse list. Serre duality in
\cref{sec:R7hodge} applies the same reflection $\lambda\mapsto
d-\lambda$ in reversed order to the Hodge slopes. At any interior
Hodge vertex for $d\le2$, the left slope is below one or the right
slope is above $d-1$. Hence one of the two tests applies. The two
open slope ranges determine the entire Newton polygon, counting
only once in the overlap. For $d=2$ fill the remaining multiplicity
with slope one. For $d=0$ every slope is zero. This proves the
low-dimensional assertions.

\subsection{Exact initial polynomials and precision}
The remaining part of \cref{thm:R8vertex} uses a computation of
the actual minimum, even when the lower bound in
\eqref{eq:sepval} is strict at every candidate positive degree.
For an integral entire series $F=\sum_k F_kT^k$ with $F_0=1$ and
$x\in\QQ$, set
\[
 b_F(x)=\max_k(axk-\vp(F_k)),\qquad
 U_F(x,Z)=\overline{p^{b_F(x)}F(p^{-ax}Z)}.
\]
The bar denotes reduction modulo the maximal ideal, with consistent
choices of fractional powers. The result is a nonzero polynomial.
For negative $x$ the pair is $(0,1)$. On products the first entry
adds and the second multiplies, since the product of nonzero
reductions remains nonzero. Applied to \eqref{eq:R8double} after
clearing denominators, this gives
\begin{align}
 b_{P_X}(x)&=\sum_{B,J,j}\epsilon_{B,J,j}
                        b_{E_{J,B}}(x-\ell_J-j),\label{eq:R8gauss}\\
 U_{P_X}(x,Z)&=\prod_{B,J,j}
           U_{E_{J,B}}(x-\ell_J-j,Z)^{\epsilon_{B,J,j}} .\nonumber
\end{align}
Division in the last expression is exact in the residue polynomial
ring after grouping numerator and denominator. This step retains
multiplicities even if factors reduce to the same polynomial.

Fix a positive-dimensional input $E=E_{J,B}$ with no zero form.
For $y\ge0$ use its own $\mathcal S(k)=\sum_c\eta_c(k)$ and put $u_{c,k}=\eta_c(k)-\eta_c(k-1)$.
Take
\begin{align}
 K_y&=\max\{k\ge0:\mathcal S(k)\le ayk\}, \nonumber\\
 s_c&=\max\Big(\{0\}\cup
   \{\lfloor ayk\rfloor-\mathcal S(k)+u_{c,k}:1\le k\le K_y\}\Big).
 \label{eq:R8cuts}
\end{align}
The sublevel boxes are finite and their dimensions tend to infinity,
as seen by increasing a single pole in a full-dimensional simplex.
The increasing entrance costs are unbounded. Hence
$\mathcal S(k)/k$ tends to infinity and is nondecreasing. This
makes the search for $K_y$ finite and permits stopping at the
first failed inequality. Dimensions can be computed over $K$ by
clearing the common denominator at each finite level, for example
using algebraic Teichm\"uller lifts.

For $1\le k\le K_y$ the error valuation in \eqref{eq:seperr}
without the cap, as supplied by \cref{thm:allcost}, is at least
\[
 \mathcal S(k)+\min_c(s_c+1-u_{c,k})\ge\lfloor ayk\rfloor+1.
\]
For $k>K_y$, \eqref{eq:sepval} places the scaled coefficient
strictly above the constant term for all $x\le y$. Thus the
determinant with cutoffs \eqref{eq:R8cuts}, read only in degrees
through $K_y$ with the displayed precisions, determines both
$b_E(x)$ and $U_E(x,Z)$ simultaneously at every $x\le y$.
One may take $y=d/2-\ell_J-j$ in \eqref{eq:R8gauss}, omitting
terms with $y<0$. Point factors are read directly.

For a polynomial the order and degree of $U_F(x,Z)$ count slopes
strictly below and at most $x$, respectively. This follows by
factoring into linear terms over a splitting field. At a root of
slope $x$ the corresponding factor in the reduction is
$1-\overline{p^{-ax}\alpha}Z$. The other terms contribute a
monomial. Thus all the break values of $b_F$ can be found by
intersecting finitely many affine functions in the calculation
above. For the inverse characters the reflected slopes give the
upper half. To recover the scalar as well in every initial
polynomial, observe that it is the product of
$-\overline{p^{-a\lambda}\alpha}$ over the smaller slopes
$\lambda$. All these normalised units are available from the
corresponding linear factors, taking inverses under duality.

Finally let $k$ be an interior vertex of $H$ and choose $x$
rational strictly between its adjacent slopes. Convexity and
\cref{thm:R7hodge} give
\begin{equation}\label{eq:R8support}
 b_{P_X}(x)\le a(xk-H(k)),\qquad
 \operatorname{NP}_{P_X}(k)-H(k)\ge xk-H(k)-b_{P_X}(x)/a .
\end{equation}
Equality in the first inequality occurs exactly at contact,
since $k$ is the unique maximiser for $H$. If $x$ is instead the
slope of a maximal linear segment of $H$, use either endpoint
for $k$. Equality then detects any contact on that segment,
and its contact interval has endpoints the order and degree of
$U_{P_X}(x,Z)$. Indeed the supporting line touches both polygons
and its face on the upper polygon must lie inside its face on
the lower one. This also explains why a single interior
coefficient on a straight segment need not detect contact.

With trivial characters use \eqref{eq:trivialstrata} and perform
the construction on each nonempty smooth stratum with its own
dimension, assuming the lifts for Hodge comparisons there. Merge
the slopes after averaging on each stratum. Inequality for the
merged lists follows by minimising the sum of ordinates over
allocations of a fixed abscissa among the factors. Equality of
the entire polygons requires equality on every stratum, since
the nonnegative gaps between the support functions add at every
$x$. This completes the proof of \cref{thm:R8vertex}.

\section{Exterior powers and strict Hodge gaps}
\label{sec:R8ext}
The special locus of evaluation hyperplanes has a familiar
complex analogue in the geometry of cyclic covers
\cite[\S2.3]{XuExt}. We give a finite-field argument with arbitrary
nontrivial characters of product one. It separates two operations
that can have different effects on a Newton bound, namely averaging
over the character orbit and taking exterior powers.

\subsection{An identity in every extension}
Represent a point of $\PP^n$ by a binary form of degree $n$ up to
scale, and evaluate at fixed vector representatives of the $r$
marked points. The resulting linear forms are in general position
by interpolation, including if a point is at infinity. Their
weighted summand on an effective divisor is multiplicative under
addition of divisors. The character relation removes the scalar
ambiguity. For a closed point of degree $h$ over $\FF_{Q^s}$ this
weight is the weight on any geometric representative computed
over $\FF_{Q^{sh}}$, since its equation is a product of the $h$
conjugate linear equations. A zero evaluation gives zero in both
descriptions.

Write $P_1(T)=\prod_{i=1}^M(1-\alpha_iT)$. The degree follows
from \cref{thm:projective} on the line. For fixed $s$, the Euler
product over closed points of $\PP^1_{\FF_{Q^s}}$ therefore gives
\[
 1+\sum_{n\ge1}S_s(\PP^n)u^n
     =\exp\left(\sum_{h\ge1} S_{sh}(\PP^1)u^h/h\right)
     =\prod_{i=1}^M(1-\alpha_i^s u).
\]
A closed point contributes a geometric series in $u^h$ with ratio
its weight times $u^h$, including repeated divisors. Extracting
$u^n$ and using the sign $(-1)^{n+1}$ in $P_n$ proves
\begin{equation}\label{eq:R8ext}
 P_n(T)=\prod_{\substack{A\subseteq\{1,\ldots,M\}\\ |A|=n}}
             \left(1-\left(\prod_{i\in A}\alpha_i\right)T\right).
\end{equation}
This proof works also when $p$ divides $n!$.

\subsection{Two orders of averaging}
For any $r$ hyperplanes in general position put $u_\rho=w_\rho-1$.
For a single character vector $\rho$ the multiplicity of slope
$j$ in dimension $n$ is
\begin{equation}\label{eq:R8hyper}
       \binom{u_\rho}{n-j}\binom{M-u_\rho}j.
\end{equation}
Indeed for $w=w_\rho$, \cref{cor:R7recipe} and
$\binom{n-v}n=(-1)^n[x^n](1+x)^{v-1}$ give the coefficient of
$t^j$ in
\[
 (-1)^j[x^n](1+x)^{w-1}(1+t)^{r-1}(1+t+tx)^{n+1-r}.
\]
To evaluate it, sum the expression without $(-1)^j$ against
$y^n$. For a series $A(x)$, summing $[x^n]A(x)(1+t+tx)^n y^n$
over $n$ gives $(1-yt)^{-1}A(y(1+t)/(1-yt))$, by checking
monomials. The resulting series is
$(1+y)^{w-1}(1-yt)^{r-1-w}$, as required.

Thus each unaveraged list is obtained from the binary list of
$u_\rho$ zeros followed by $M-u_\rho$ ones, by taking sums over
$n$-subsets. For the first inequality of \cref{thm:R8ext},
consider any $k$ such subsets and let $c_i$ count the occurrences
of $i$. For increasing slopes, arranging the $c_i$ in decreasing
order can only decrease the weighted sum, and this rearrangement
is realised by relabelling the subsets. With decreasing $c_i$,
summation by parts and $\mathcal N_1\ge H_1$ give the inequality
of weighted sums. Taking minima proves the polygon inequality
at every integer.

For $1\le n<M$ the sum of squares of all $n$-subset sums of
a list $\lambda$ is
\[
 \binom{M-2}{n-1}\sum_i\lambda_i^2+
 \binom{M-2}{n-2}\left(\sum_i\lambda_i\right)^2,
\]
with negative lower indices giving zero. Equality of exterior
polygons therefore implies equality of sums of squares of the
two original lists. For increasing lists $\lambda$ of $\mathcal N_1$
and $\delta$ of $H_1$, summation by parts with the increasing
weights $\lambda_i$ gives
$\sum_i\lambda_i(\lambda_i-\delta_i)\le0$. Indeed, writing
$D_j=\sum_{i\le j}(\lambda_i-\delta_i)$, we have $D_j\ge0$
and $D_M=0$. The sum is therefore
$-\sum_{j<M}D_j(\lambda_{j+1}-\lambda_j)$. Equal sums of squares
make this half the squared distance, so the two lists coincide.

For the second inequality put $s_u(A)=n-|A\cap\{1,\ldots,u\}|$.
The minimum of the average of the sums over $k$ distinct subsets
is at least the average of the separate minima. Equality for all
$k$ is equivalent to a common ordering of the subsets by increasing
$s_{u_\rho}$. In fact, order by the averages and take successive
prefixes. Equality forces every prefix to minimise separately for
every $\rho$, proving necessity. Such an order exists exactly
when no two subsets reverse a strict comparison. If there are
no reversals, ordering by the averages works, since a tie in the
average then implies a tie throughout.

For $u<v$ a reversal requires the difference of the two prefix
counts to change sign between $u$ and $v$. This needs $u\ge1$,
$v\le M-1$, $v-u\ge2$, and at least two elements in each set
difference, hence $2\le n\le M-2$. Conversely take one label at
most $u$ and one above $v$ in the first subset, and two between
$u+1$ and $v$ in the second. Fill both with the same $n-2$ other
labels. This gives a reversal and completes the proof of
\cref{thm:R8ext}. When $n=M$ all three polygons are determined
by the common endpoint.

\subsection{A sharp bound on the evaluation locus}
For $r=6$, all $\theta_i=1/3$ and $p\equiv2\bmod3$, take $a$ even.
The two values of $u_\rho$ are $1,3$. Writing repetitions as
superscripts in parentheses, the three relevant slope lists are
\begin{align*}
 H_1&:\quad 0,\ (1/2)^{(2)},\ 1,\\
 H_2&:\quad (1/2)^{(3)},\ (3/2)^{(3)},\\
 H_1^{[2]}&:\quad (1/2)^{(2)},\ 1^{(2)},\ (3/2)^{(2)} .
\end{align*}
In particular the ordinate at $3$ exceeds the ambient Hodge
ordinate by at least $1/2$. Evaluation lines correspond to six
dual points on a smooth conic, by the Veronese parametrisation.
The assertion is geometric, since extending the finite field
raises reciprocal roots to the extension degree and preserves
the normalised slopes.

For every such $p$ the sharper bound is attained on a nonempty
open set of the six-point configurations. To see existence directly
use the roots of $F(x)=1+t x^3+x^6$ over a splitting field.
This sextic is separable outside $t^2=4$. Put $\nu=(p^2-1)/3$.
With the character $1/3$, the active copy of size one alternates
with a copy of size three. The return map after two digits on
the one-dimensional copy is multiplication modulo $p$ by
\[
                       [x^{p^2-1}]F(x)^\nu .
\]
Indeed \eqref{eq:kummerinverse} modulo $p$ leaves only length
one blocks, so the two-step matrix is their twisted product
modulo $p$. This coefficient is monic of degree $\nu$ in $t$.
Choose a separable specialisation where it is nonzero, extending
the ground field if necessary. On repeating the two-step return
with its Frobenius twists the product is still nonzero. The
cyclic determinant modulo $p$ thus has degree one in $T$ by
starting the cycle on the one-dimensional copy. Equation
\eqref{eq:R8strip} transfers this to $P_1$. The coefficient
condition is open in the binary sextic. The inverse character
is a Frobenius conjugate, so duality forces a slope one as well.
The two remaining slopes must equal $1/2$ by the Hodge bound
and the endpoint. This proves sharpness without a generic
ordinarity theorem for curves. Related results on generic
ordinarity of covers of the line are discussed in
\cite{LMS8,Blache8}. The obstruction here occurs in dimension
two after taking the exterior power.

\section{A determinant for plane divisors of total degree six}
\label{sec:R8six}
The strict gap on the conic locus raises two questions. Can the
ambient polygon be attained in general position, and is the conic
condition the only obstruction there? A divided two-step coefficient
answers both questions. The calculation also allows other characters
and smooth divisors of higher degree.

\subsection{Three paired weights}
Take positive integers $s_1+s_2+s_3=p+1$ and put
$\tau_i=1-s_i/(p+1)$. Assign the exponents
$\tau_1,\tau_2,\tau_3,\tau_1,\tau_2,\tau_3$ to six linear forms.
One may group slots of the same exponent and replace each group by
a homogeneous form of degree the size of the group. Write $f_j$ for
these forms and $\theta_j$ for their assigned exponents. We require
the smooth intersection conditions of \cref{thm:projective} in
$\PP^2$, and take $Q=p^{2h}$. The two weights $w$ are $4$ and $2$,
as multiplication by $p$ interchanges $\theta$ with $1-\theta$.

Let $q_0=p^2$, let $\mathcal V$ consist of the three permutations
of $(2,1,1)$ and use three homogeneous variables $\mathbf x=(x,y,z)$.
Choose homogeneous lifts of the forms of their prescribed degrees. Define
\begin{equation}\label{eq:R8six}
 C_{uv}=\frac1p[\mathbf x^{q_0 u-v}]
           \prod_j f_j^{(q_0-1)\theta_j}\pmod p
     \quad(u,v\in\mathcal V),\qquad \mathcal D=\det C .
\end{equation}

\begin{theorem}\label{thm:R8six}
The entries in \eqref{eq:R8six} are defined by polynomials over
$\FF_p$ in the coefficients of the forms. For $m=3+\frac12\sum_j d_j^2$, the slopes are
three copies each of $1/2$ and $3/2$, together with $m-6$ copies
of $1$, exactly when $\mathcal D\ne0$.
This holds on a nonempty open set for every grouping above, at
every prime. On the complementary locus the Newton ordinate at
$3$ is strictly greater than $3/2$.

For six lines with the same cubic character and $p\equiv2\bmod3$,
the locus of failure in general position contains the locus of
six dual points on a conic. The two loci coincide as sets at $p=2$.
For each $p\ge5$ in this congruence class, there are also failures
in general position away from the conic, over a finite extension.
\end{theorem}
\begin{proof}
First the polygon follows from \cref{cor:R7recipe} for arbitrary
groupings. To compute the degree use inclusion-exclusion. A smooth
plane curve of degree $e$ has Euler characteristic $3e-e^2$, and
the pair intersections contribute $\sum_{i<j}d_i d_j$.
The degree is therefore
\[
       m=3-18+\sum_j d_j^2+\sum_{i<j}d_i d_j
          =3+\frac12\sum_j d_j^2 .
\]
In general
$h^0=\binom{w-1}{2}$ and $h^2=\binom{5-w}{2}$ by Serre duality.
The averaged slopes are $1/2$ three times, $1$ with multiplicity
$m-6$, and $3/2$ three times. For six lines $m=6$.

The active copies of \cref{ss:kummersetup} have dimension three
with the indicated homogeneous interior indices, since $w=4$.
Indeed the two positive affine indices become three positive
homogeneous indices by adjoining their deficit from $w$. They
are precisely the positive compositions of $w$ into three parts.
All other copies have dimension zero since $w=2$. The two-digit
matrix on an active copy is therefore connected and divisible by
$p$, by \eqref{eq:kummerinverse}. Its untwisted matrix is precisely
$pC$ before reduction, using homogeneity for the omitted coordinate.
This divisibility is coefficientwise in the universal polynomials
over $\ZZ$. Indeed modulo $p$ the two digits split by the
Frobenius identity, and there is no intermediate interior index.
This proves independence of the lift in \eqref{eq:R8six}.

Put $T=Z/p^h$ in the determinant by setting $z=p^{-1/2}v$
with $Z=v^{2h}$. A connected entry of length $2j$ in
\eqref{eq:kummerinverse} now has valuation at least $2j-1-j=j-1$.
Only $j=1$ survives. The $h$ active copies form a cycle, yielding
\[
 \overline{P_X(Z/p^h)}
   =\det\left(1-Z\,\sigma^{2h-2}C\cdots\sigma^2 C\,C\right),
\]
where the product consists of $h$ twists starting at $\sigma^0$,
and \eqref{eq:R8strip} removes the positive shifts. Indeed block
elimination along the cycle reduces its determinant to this
one, without division by $h$. The coefficient at $Z^3$ is nonzero
precisely when $\mathcal D\ne0$. This is contact at the first break.
The inverse character gives the same slopes by Frobenius conjugacy.
Duality forces contact at the reflected break as well, and convexity
then forces equality throughout.

To see nonvanishing, specialise the six slots to
\[
                     x,\ y,\ z,\ y+z,\ z+x,\ x+y
\]
in that order, multiplying inside each group. This tuple serves
only to evaluate a polynomial and need not be transverse. Put
$b_i=(p-1)s_i$. The maximum exponent of each variable in the
product is $2(q_0-1)$ since $b_1+b_2+b_3=q_0-1$.
An off-diagonal entry requires $2q_0-1$ and vanishes. For the
diagonal entry indexed by the doubled first coordinate one takes
the maximum power of $x$, leaving
$\binom{b_2+b_3}{b_2}$ as coefficient. The other two entries
follow by symmetry of the construction. In base $p$ the digits
of $b_i$ are $p-s_i$ in the units place and $s_i-1$ in the next.
Adding any two produces exactly one carry, so each binomial has
valuation one. This proves nonvanishing of the divided determinant.
The open set so obtained meets the nonempty transverse open of the
irreducible coefficient space over $\overline{\FF}_p$.

For the cubic case use $\theta=2/3$, which has the same slopes
as its inverse. The conic obstruction follows from
\cref{thm:R8ext} after extending the field. In general position
a conic through the six dual points must be smooth, since two
lines can contain at most four of them.

Suppose $p=2$. Normalise the first three lines to the coordinates,
and write the remaining three as
$L_i=a_i x+b_i y+c_i z$ with all coefficients nonzero.
Write $G=\prod_i L_i$ and $g_{ijk}=[x^iy^jz^k]G$. The first row
of $C$, ordering by the doubled coordinate, is
\[
       (g_{300}g_{111}+g_{210}g_{201},\
         g_{300}g_{201},\ g_{300}g_{210}).
\]
Indeed these are the cross terms of $(xyzG)^2$ at the required
exponents divided by two. Set $R$ equal to the matrix with rows
$(b_i c_i,c_i a_i,a_i b_i)$. Expanding the row above in the
coefficients of the three lines, its first entry is
$(\prod_i a_i)^2\sum_i b_i c_i/a_i^2$, and the other two follow
by the same multiplication. Thus
\[
 C=\operatorname{diag}\big((\prod_i a_i)^2,
            (\prod_i b_i)^2,(\prod_i c_i)^2\big)
       \begin{pmatrix} (a_i^{-2})_i\\ (b_i^{-2})_i\\ (c_i^{-2})_i\end{pmatrix}R,
       \qquad \mathcal D=(\det R)^3 .
\]
The middle matrix is the entrywise square of the transpose of
$R$ with its $i$th row divided by $a_i b_i c_i$ before transposing.
The equation $\det R=0$ is exactly the conic condition, since a
quadratic form vanishing at the three coordinate points is a
linear combination of $yz,zx,xy$.

Finally suppose $p\ge5$ and write $\nu=(q_0-1)/3$. In the full
space of ordered line coefficients specialise the product of the
six lines to
\[
 F_t=xyz(x+y+t z)(y+z)(z+x).
\]
The six dual points lie on no conic for any $t$, since the last
two noncoordinate points force the coefficients of $yz,zx$ to
vanish and the remaining point forces that of $xy$ to vanish.
In $F_t^{2\nu}$ the first two rows still have only their diagonal
entries, each $\binom{2\nu}\nu/p$ after division. The last
diagonal entry before division is
\[
 \sum_{0\le i,j\le\nu}
 \binom{2\nu}{\nu-i,\nu-j,i+j}
 \binom{2\nu}i\binom{2\nu}j t^{i+j}.
\]
Here $i,j$ count the terms $x,y$ chosen from $z+x,y+z$.
The derivative at zero is $4\nu^2\binom{2\nu}\nu$.
Consequently $\mathcal D(F_t)$ has nonzero derivative at zero
modulo $p$ and hence has a root over $\overline{\FF}_p$.

This root may represent a nontransverse arrangement. Take an
irreducible component of $\mathcal D=0$ through that tuple in the
affine space of six coefficient vectors. It is a hypersurface and
is not contained in the closed conic locus. It cannot be contained
in the nontransverse locus either. The latter is the union of the
irreducible determinants of triples of coefficient vectors. If
one such hypersurface were a component, permutation symmetry
would force every triple determinant to divide $\mathcal D$.
But the earlier nonzero specialisation has a dependent triple.
The chosen component therefore meets the open set of general
position off the conic, which proves the final claim.
\end{proof}

\subsection{A complete digit criterion for six lines}
The paired construction has the advantage of a diagonal witness.
For arbitrary characters one can instead split the divided
coefficient into two smaller matrices. We now drop the pairing
and allow any orbit for which the weights alternate between four
and two. This treats cases in which the inverse character belongs
to a different orbit.

Take six nontrivial exponents $\theta_i$ on lines in general
position. Write $a=2h$, necessarily even since the weights alternate,
and $w_c=\sum_i\theta_{i,c}$ for these six lines. Number the copies
so that $w_0=4$, after a Frobenius conjugation if necessary.
For each even $c$ modulo $2h$ put
\[
 k_i=p\theta_{i,c+1}-\theta_{i,c},\qquad
 n_i=p\theta_{i,c+2}-\theta_{i,c+1}.
\]
Here $k_i,n_i$ depend on $c$. Their sums over six indices
are $2p-4$ and $4p-2$ respectively. All digits lie between zero
and $p-1$.

\begin{theorem}\label{thm:R8digits}
On the space of ordered sextuples of lines in general position
over $\overline{\FF}_p$, the averaged Hodge polygon is attained on
a nonempty open set if and only if, at every even copy,
\begin{equation}\label{eq:R8digit}
                       k_i\le p-2,\qquad n_i\ge1
                  \qquad(1\le i\le6).
\end{equation}
If a condition fails, contact at the middle vertex is impossible
for every sextuple. When the conditions hold, equality on a
nonempty open set persists on grouping slots of equal exponent
into arbitrary forms of the corresponding degrees.
\end{theorem}

For example, if $\theta_i=1-s_i/(p+1)$ with $1\le s_i\le p$
and $\sum_i s_i=2(p+1)$, the condition is precisely that no
$s_i$ equals $p$. For every odd prime the list
$(p,p-2,1,1,1,1)$ therefore gives a family in which the averaged
bound is everywhere strict at the middle vertex.

\begin{proof}
Under the alternating weight hypothesis the calculation leading
to \eqref{eq:R8six} is unchanged except that the matrix on each
active copy before the coefficient twist now reads
\[
 C_{uv}=\frac1p[\mathbf x^{p^2u-v}]
                     \prod_i f_i^{k_i+p n_i}\pmod p .
\]
The degree-three coefficient of the scaled polynomial is the
negative product of the determinants of these matrices with their
respective twists. The three slopes $1/2$ and the three slopes
$3/2$ in the averaged list give only one interior vertex. Thus
equality for six lines is equivalent to invertibility at all
active copies.

\emph{Step 1. Splitting the two-digit matrix.}
Use three of the lines as coordinate axes and write
$f_{3+j}=L_j=\sum_i M_{ij}x_i$ for $1\le j\le3$.
Write $\mathbf1=(1,1,1)$ and $v_r=\mathbf1+\mathbf e_r$.
For $j=1,2,3$ set
\[
 B_{rj}=[\mathbf x^{p v_r-\mathbf1}]
           \prod_{i=1}^6 f_i^{n_i-\delta_{i,3+j}},\qquad
 D_{js}=\frac1p[\mathbf x^{p\mathbf1-v_s}]
                          L_j^p \prod_{i=1}^6 f_i^{k_i}.
\]
Read $B_{rj}$ as zero if $n_{3+j}=0$. These formulae give
matrices modulo $p$ and
\begin{equation}\label{eq:R8BD}
              C=B^{(p)}\operatorname{diag}(n_4,n_5,n_6)D,
\end{equation}
with the superscript denoting entrywise Frobenius.
Indeed expand each $f_i^p$ as the sum of its pure $p$th powers
and its mixed terms. The mixed terms are divisible by $p$ and
occur only for the three moving lines. Using no mixed terms
requires a low exponent vector $e$ with $e+v_s$ a positive
multiple of $p$ in every coordinate. This is impossible since
$|e+v_s|=2p$. With just one mixed term the total becomes $3p$,
so $e+v_s=p\mathbf1$. None of the pure terms of $L_j^p$ can
contribute to $D$ as every requested coordinate is below $p$.
All other contributions vanish after division and reduction.
This proves \eqref{eq:R8BD}. If some $n_i=0$, choose that line
among the moving ones. If some $k_i=p-1$, take that line as a
coordinate and the corresponding column of $D$ vanishes.
Either forces failure of contact. Changing coordinates preserves
the character sum, and multiplying a line by a scalar changes
the roots only by a unit.

\emph{Step 2. A generic rank calculation.}
We show that $B$ is generically invertible for all
$1\le n_i\le p-1$ with sum $4p-2$. First, the choice of the
three axes is immaterial. In the homogeneous polynomials of
degree $4p-3$ modulo sums of partial derivatives of forms of
degree $4p-2$, a basis consists of the three monomials
$\mathbf x^{p v_r-\mathbf1}$. Indeed every other monomial admits
an antiderivative in at least one variable. The quotient is
invariant under linear changes of variables by the chain rule.
Project all six products $\prod_i f_i^{n_i}/f_j$ to this quotient.
Differentiating the product gives three relations whose
coefficients on the axis columns are invertible as a matrix,
since the first three $n_i$ are nonzero modulo $p$. Thus the
last three columns span the same image as all six. This proves
the assertion about the axes.

Write the six numbers $p-1-n_i$ in increasing order as
$a\le b\le c'\le d'\le e\le f$. They sum to $2(p-2)$.
Choose axes and moving lines in orders such that
\[
 (u_1,u_2,u_3)=(b,a,c'),\qquad
 (v'_1,v'_2,v'_3)=(p-1-e,p-1-f,p-1-d'),
\]
where $u_i=p-1-n_i$ for the axes and $v'_j=n_{3+j}$.
For entry $B_{rj}$ the monomials in $M$ correspond to nonnegative
integer tables of row sums $u_i+p\delta_{ir}$ and column sums
$v'_l-\delta_{lj}$. The sums of the margins agree. All multinomial
coefficients are nonzero modulo $p$, since the column sums are
less than $p$.

For a table give a monomial weight equal to the sum of its four
northwest rectangle totals with side lengths $i,l\in\{1,2\}$.
The maximum for each rectangle is
\[
 \min\{U_i+p\,\mathbf1_{r\le i},\
                V_l-\mathbf1_{j\le l}\},\qquad
 U_i=\sum_{s\le i}u_s,\quad V_l=\sum_{s\le l}v'_s.
\]
All four maxima are realised simultaneously by a unique table.
Indeed partition the same integer interval successively into row
intervals and into column intervals of the prescribed sizes and
use the sizes of their intersections. The rectangle totals and
margins determine the table by differences.

For a determinant permutation, summing the maximum of a fixed
rectangle over its three entries gives a constant independent of
the permutation, less
\[
 \#\{r\le i:\ \pi(r)\le l\}\quad\text{if }U_i<V_l\le U_i+p,
\]
and just a constant otherwise. This follows by comparing the
effect of subtracting one from the second argument of the
minimum in each of the two row ranges. The reverse permutation
minimises every such count. The conditions hold in particular for
$(i,l)=(1,2),(2,1)$ since
$a+c'+d'\le p-2$ and $a+b+e\le p-2$, each triple being bounded
by its complementary triple in sum. Indeed
$V_2=p+1+U_3-v'_3$ and $V_1=v'_1$. Minimising these two counts
forces $\pi(1)=3$ and $\pi(3)=1$. Thus the highest-weight term
in the determinant occurs exactly once and has nonzero coefficient.
This proves the generic rank assertion.

\emph{Step 3. Transposition.}
Suppose $k_i\le p-2$. Repeat the calculation for $B$ with
new exponents $p-1-k_i$, taking the last three indices as axes
and the first three as moving, and using matrix $M^{\mathrm t}$.
The resulting matrix is $D$ up to invertible row and column
scalings. To verify this, the tables for $D_{js}$ in variables
$M_{il}$ have row sums $p-1-k_i-\delta_{is}$ and column sums
$k_{3+l}+p\delta_{lj}$. Their transposes are exactly the tables
for the new entry $(j,s)$. All individual entries are less than
$p$. In the original coefficient the numerator is
$\prod_l(k_{3+l}+p\delta_{lj})!/p$, a unit depending only on
$j$ after division. In the new coefficient the numerator is
$\prod_i(p-1-k_i-\delta_{is})!$, a unit depending only on $s$.
The common denominator is the product of the cell factorials.
This proves the claim. The new exponents sum to $4p-2$, so Step~2
applies.

Under \eqref{eq:R8digit}, all determinants in \eqref{eq:R8BD}
are therefore generically nonzero. Intersect the finitely many
open conditions, including general position, on the irreducible
parameter space. This argument gives a nonempty open over the
algebraic closure and hence points over finite extensions. It
does not require rational points over the original field.

For grouped slots the same divided matrices, using the powers of
the grouped forms, detect the first break as before. Their
determinants are nonzero polynomials because specialising to
products of the corresponding lines recovers the ungrouped
calculation. The inverse character list also satisfies
\eqref{eq:R8digit}, since its low and high digits are respectively
$p-1-n_i$ and $p-1-k_i$ from the next low step in the latter case.
Apply the same argument and intersect the two open sets with the
smooth transverse open of the grouped parameter space. Duality
then gives both breaks. This proves the theorem.
\end{proof}

\section*{Open questions}
\begin{question}
Can the pointwise comparison of \cref{thm:R7hodge} be formulated
intrinsically for transverse pairs without a smooth lift? The
construction here uses the lift to read the Hodge filtration.
\end{question}
\begin{question}
For six lines whose weights do not alternate between four and
two, which digit conditions characterise generic contact with the
averaged polygon? Even in the alternating case, the nonempty
geometric open supplied by \cref{thm:R8digits} leaves open the
existence of a point over a prescribed ground field.
\end{question}

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883855}{10.5281/zenodo.25883855}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
For \cref{sec:projective}, \file{projective.py} compares both sides
of the face identity leading to \eqref{eq:projectivefaces} in
$16$ finite fields and dimensions taken together. The examples
use the quadratic character on $\sum_{i=0}^N x_i^2$, with and
without a trivial character on $\sum_{i=0}^N(i+1)x_i^2$.
Distinct nonzero diagonal coefficients in the second form give
transversality on every coordinate subspace.

The script \file{check.py} in the six-line calculation checks the
exterior-power comparison on $5148$ signature triples, the coordinate
shifts, and the characteristic-two determinant as a polynomial identity.
The script \file{digits.py} compares the two-step matrix product
with direct coefficient extraction in characteristics $2,3,5,7$.
The checks are finite tests of the formulas. The proofs apply to
all the indicated primes and character data.

\section*{Preparation and reproducibility}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.

\end{document}